\documentclass[12pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[letterpaper,top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{xcolor,microtype,tikz}
\usepackage[affil-it]{authblk}
\usepackage[
 backend=biber,style=alphabetic,sorting=nyt,maxnames=99,
 giveninits=true,doi=true,url=false,isbn=false,eprint=true
]{biblatex}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{
 pdftitle={Global regularity for the periodic De Gregorio equation},
 pdfauthor={Zhenyu Sun},
 pdfkeywords={De Gregorio equation, Hilbert transform, vortex stretching, Schwarzian derivative, Fisher information, global regularity}
}

\AtBeginBibliography{\raggedright}
\DeclareFieldFormat{doi}{\mbox{\mkbibacro{DOI}\addcolon\space\href{https://doi.org/#1}{\nolinkurl{#1}}}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,d}
\newcommand{\fp}{\operatorname{fp}}
\newcommand{\pv}{\operatorname{pv}}
\newcommand{\sg}{\operatorname{sgn}}
\newcommand{\D}{\mathcal D}
\newcommand{\F}{\mathcal F}
\newcommand{\calE}{\mathcal E}
\newcommand{\la}{\lesssim}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\sH}{\mathsf H}
\newcommand{\Act}{\mathcal Z}
\newcommand{\Sel}{\mathcal U}
\newcommand{\Centers}{\mathcal S}
\newcommand{\gam}{\gamma}
\numberwithin{equation}{section}

\title{Global regularity for the periodic De Gregorio equation}
\author{Zhenyu Sun}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove global regularity for the De Gregorio equation on the circle
for smooth real initial vorticity of arbitrary mean. The zero set may
have accumulation points or contain intervals. The main step is to
exclude unbounded vorticity in a neighborhood of a zero of infinite
order. A curvature inequality for the pressure gives a weighted estimate
for the Schwarzian derivative of the flow. On a short interval of labels
with one flat endpoint, sustained expansion at both endpoints then
bounds the Jacobian by a power of the reciprocal interval length.
Flatness of the initial vorticity dominates this expansion.

Unbounded growth can thus occur only near finitely many isolated zeros.
The other sign intervals still enter the nonlocal velocity. We
control their contribution by taking finite parts with weights
determined by the conserved slopes at the zeros. Finally we assign
each principal sign interval to a single moment. A simultaneous
comparison of the resulting quadratic forms gives the estimate
needed for continuation.
\end{abstract}

\tableofcontents
\clearpage

\section{Introduction}\label{intro}

At a zero of the vorticity the stretching term in the De Gregorio
equation vanishes. Yet it is precisely near such a zero that one
must look for a possible singularity. To see the difficulty, let
$X(t,\alpha)$ be the position at time $t$ of the particle with label
$\alpha$. The vorticity of this particle is
\[
 w(t,X(t,\alpha))=w_0(\alpha)X_\alpha(t,\alpha).
\]
If $w_0$ vanishes to infinite order at $\alpha_*$, any power
bound on the expansion in terms of $|\alpha-\alpha_*|^{-1}$ will
suffice near $\alpha_*$. The conservation of total length,
$\int_\T X_\alpha\,\dd\alpha=2\pi$, by itself gives no such
pointwise bound. For the particles that could carry large vorticity
we will obtain one from the curvature of the pressure.

\subsection{The equation and the result}

On $\T=\R/(2\pi\mathbb Z)$ let $H e^{inx}=-i\sg(n)e^{inx}$,
with $\sg(0)=0$. We consider
\begin{equation}\label{dg}
 w_t+uw_x=qw,\qquad q=u_x=Hw,\qquad \int_\T u\dd x=0 .
\end{equation}
The normalization of the velocity fixes the freedom of
time-dependent translation. The mean $m=(2\pi)^{-1}\int_\T w\dd x$
is conserved, since its derivative is $\pi^{-1}\int_\T wHw\dd x=0$.
We put $f=Hu$, so $f_x=m-w$.

\begin{theorem}\label{global}
For every $w_0\in C^\infty(\T;\R)$ there is a unique solution of
\eqref{dg} with $w(0)=w_0$ and $w\in C^\infty(\R\times\T)$.
For every $T>0$ one has
\[
 \sup_{|s|\le T}\|w(s)\|_{H^3}
       +\int_{-T}^T\|Hw(s)\|_\infty\dd s<\infty .
\]
\end{theorem}

In particular, the sum of the absolute strains along any $N$ zero
trajectories has time integral at most $N$ times the integral above.

De Gregorio~\cite{DG90,DG96} introduced the transport term
in~\eqref{dg}. Without transport, the mean-zero
Constantin--Lax--Majda model~\cite{CLM} has the pointwise evolution
$\partial_t(q+iw)=(q+iw)^2/2$. At a zero of $w$ with $q>0$ this
gives a pole in finite time. With transport the strain along the
particle acquires a nonpositive pressure term. The question of
global smoothness on the circle, studied numerically
in~\cite{OSW}, turns on how effectively this term limits expansion.
The distinction between the line and the circle matters here.
Chen, Hou and Huang~\cite{CHH} constructed smooth compactly supported
data leading to blowup on the line. One place where we use the
circle is the estimate of the total mass by interactions with
periodic copies in Lemma~\ref{ordered}.

Let $D_t=\partial_t+u\partial_x$ and take the lift of the flow with
$X_t=u(t,X)$ and $X(0,\alpha)=\alpha$. Direct differentiation gives
\begin{equation}\label{flow}
 J=X_\alpha,\qquad J_t=q(t,X)J,\qquad w(t,X)=w_0J,\qquad
 D_t w_x=wq_x .
\end{equation}
Zeros move with the flow and keep their slopes. Write $s_z=|w_x(z)|$
at a zero and call each component of $\{w\ne0\}$ on the lift a
\emph{sign arc}. At an isolated zero $z$ set $\sigma_z=1,-1,0$
for an upward crossing, a downward crossing or a contact, respectively.
We count and sum over zeros and arcs once per period unless we specify
a range on the lift.

For mean-zero $w_0$ with exactly four zeros, all simple,
Theorem~\ref{global} requires neither reflection symmetry nor equal
values at the two local minima of a periodic primitive of $w_0$.

\subsection{What changes when zeros accumulate}

For positive vorticity the last identity of~\eqref{flow} gives
\[
 \frac{d}{dt}\int_\T\frac{w_x^2}{w}\dd x
       =2\int_\T w_x H w_x\dd x=0 .
\]
This conservation law underlies the one-sign result of Lei, Liu
and Ren~\cite{LLR}. For odd data, a sign condition on a half-period
allows a different use of the cancellations in the Hilbert
transform~\cite{Chen,HQS}. Results based on distinguished zeros
and on arcs of weak sign appear in~\cite{S1,S2,S3}. For a finite
zero set, the argument of~\cite{S4} allows even isolated zeros of
infinite order. Its constants depend on the number and separation
of the zeros. Such constants do not give a passage to the limit
when infinitely many sign changes accumulate at one point.

For example, consider the periodic function
\[
 w_0(x)=(2+\sin x)\exp\!\left(-\frac1{1-\cos x}\right)
                \sin\!\left(\cot\frac x2\right),
 \qquad x\notin 2\pi\mathbb Z .
\]
It extends smoothly by zero at the origin, where it is flat. Its
zeros in $(0,\pi)$ include the solutions of $\cot(x/2)=j\pi$ for
every positive integer $j$. A bound at the label $0$ alone would
say nothing about the vorticity on the intervening arcs. What we
need is a bound on a whole neighborhood of labels.

Suppose there is a finite maximal time. On a short interval
preceding it, call a label exceptional if the vorticity is unbounded
on the particles from every neighborhood of that label.
Sections~\ref{pressuresection}--\ref{reduction} show that the
exceptional labels form a finite set of isolated zeros. The key
point in Section~\ref{flatsection} is a strict inequality for the
coefficient of $F_\alpha^2$ in an upper bound for $F_{\alpha\alpha}$,
where $F=\log J$. It allows us to take a power $J^{-p}$ with $p<1$
and second derivative bounded below. A large value of $J$ must then
persist over enough labels to be constrained by the total length.
Every accumulation point of zeros is flat, so excluding flat labels
leaves only finitely many exceptional ones.

\subsection{Two orders of the signs}

A bound on the vorticity on the other arcs does not bound their
strain. We must keep those arcs in the equation. Two different
integrals of pairs $x<y$ on the lift explain how to do this.

The first integral pairs positive vorticity at $x$ with negative
vorticity at $y$, with weight $(y-x)^{-4}$. These are the signs
that can produce positive strain at an intermediate zero. The
integral diverges logarithmically at a simple downward crossing.
The coefficient of the logarithm is conserved by~\eqref{flow}.
Sections~\ref{orderedsection} and~\ref{budgets} use the finite part
to estimate the mass and the strain. At each active zero we add a
linear term in the label to an auxiliary transported profile.
The velocity is computed from $w$ throughout.

The second order of signs arises on differentiating the finite
part $\F$ of $\int w_x^2/|w|$. Now a negative point followed by
a positive point contributes with a positive sign. A signed
inverse-square moment about an intervening zero can offset this
contribution. In Sections~\ref{signedsection} and~\ref{improve}
we use the entire periodic lift for each moment. The resulting
estimates control the distortion of the flow, but several moments
can count the same vorticity. In Sections~\ref{disjoint}
and~\ref{comparison} we assign each principal arc to just one
moment and compare all the mixed terms at once. This recovers
a positive coefficient of $\F$ in the estimate used in
Section~\ref{closure}.

\subsection{Continuation in the smooth class}\label{local}

We recall the short-time argument to specify the continuation
criterion for arbitrary mean. See also~\cite{JSS,HQS} for local
theory. For each integer $k\ge3$ set
$N_k^2=\|w\|_2^2+\|\partial_x^k w\|_2^2$. On a smooth interval,
\begin{equation}\label{soblocal}
 \left|\frac{d}{dt}N_k^2\right|
 \le C_k(\|q\|_\infty+\|w\|_\infty)N_k^2 .
\end{equation}
Indeed the top transport term is integrated by parts. The terms
$w\partial_x^k q$ and $q\partial_x^k w$ have the required $L^2$
bounds. For $0<j<k$ use H\"older with exponents $2k/j$ and
$2k/(k-j)$ on $\partial_x^j w\,\partial_x^{k-j}q$. The $L^p$
boundedness of $H$ and the one-dimensional interpolation inequality
\[
 \|\partial_x^j w\|_{2k/j}
 \le C_k \|w\|_\infty^{1-j/k}\|\partial_x^k w\|_2^{j/k}
\]
give the same bound. One may subtract the mean before
interpolating. The undifferentiated energy follows directly
from~\eqref{dg}.

The estimates hold also for the orthogonal Fourier projections of
the equation onto $|n|\le n_0$, since the projection disappears
in each energy pairing. At $k=3$, Sobolev embedding gives a common
existence time depending only on $N_3(0)$. On this interval
\eqref{soblocal} bounds every higher norm, and the equation bounds
the time derivatives in one lower Sobolev space. Compactness and
a diagonal subsequence give a smooth solution. For uniqueness,
the $L^2$ estimate for the difference uses
$\|\delta u\|_\infty+\|\delta q\|_2\le C\|\delta w\|_2$.
Thus a uniform $H^3$ bound up to a finite endpoint suffices to
continue the smooth solution beyond it.

\section{The pressure and its curvature}\label{pressuresection}

Along a particle the evolution of the strain has a term of definite
sign. With $u_n=(2\pi)^{-1}\int_\T u(x)e^{-inx}\dd x$, put
\[
 P(x)=2\sum_{k\ge1}(2k-1)
          \left|\sum_{n\ge k}u_ne^{inx}\right|^2 .
\]
We shall use the pressure identity~\cite{BKP,S2,S4} in two forms.
With $y(t,\alpha)=J(t,\alpha)^{-1/2}$ they read
\begin{equation}\label{pressure}
 \begin{aligned}
 D_t q&=\tfrac12(q^2-w^2+m^2)-P,\\
 y_{tt}+\tfrac14m^2y
     &=\frac{w_0(\alpha)^2}{4y^3}+\tfrac12 P(t,X)y .
 \end{aligned}
\end{equation}
Indeed, squaring $w+iHw$, which has only nonnegative frequencies
and constant coefficient $m$, gives
$H(wHw)=(q^2-w^2+m^2)/2$. Since $w_x=-Hu_{xx}$, the transport
terms in $D_t q$ add up to $uu_{xx}+H(uHu_{xx})$. In the negative
of this expression, the terms with frequencies of like sign cancel.
For $n,j>0$, the two orders of $n,-j$ give the coefficient
$2\min(n,j)^2$ on $u_n\overline{u_j}e^{i(n-j)x}$. Summing the
odd integers through $2\min(n,j)-1$ recovers the formula for $P$.
The equation for $y$ follows from $y_t=-q(t,X)y/2$ and
$w(t,X)=w_0/y^2$.

Where $w_0\ne0$ the inverse cube in~\eqref{pressure} opposes
the decrease of $y$. Its coefficient vanishes precisely at the
labels where we most need to estimate the expansion. We will
compare neighboring particles there. This brings in two spatial
derivatives of $P$.

\subsection{A positive expression for the curvature}

\begin{lemma}[Pressure curvature]\label{curv}
At each point put $\Lambda=P_{xx}+(q_x^2+w_x^2)/2$. Then
\begin{equation}\label{curvature}
 \Lambda\ge\kappa q^2,\qquad |P_x|^2\le\tfrac23 P\Lambda,
 \qquad \kappa=\tfrac13 .
\end{equation}
\end{lemma}
\begin{proof}
At a fixed point $x$ write the Fourier tails and their successive
integrals as
\[
 T(r)=\sum_{n\ge r}u_ne^{inx},\qquad
 U(r)=\int_r^\infty T(v)\dd v,\qquad
 V(r)=\int_r^\infty U(v)\dd v,\qquad r>0 .
\]
Then $P=4\int_0^\infty r|T|^2\dd r$. The terms containing $irT$
in $T_x=irT+iU$ drop out of the first derivative. Using also
$U_x=irU+2iV$, we find
\begin{align*}
 P_x&=8\Re\int_0^\infty irU\overline T\dd r,\\
 P_{xx}&=8\Re\int_0^\infty r(|U|^2-2V\overline T)\dd r .
\end{align*}
In the variable $r$ we have $U'=-T$ and $V'=-U$ almost everywhere.
Integration by parts therefore gives
\[
 \Re\int_0^\infty rV\overline T\dd r
   =\tfrac12|V(0)|^2-\int_0^\infty r|U|^2\dd r .
\]
The only negative term in $P_{xx}$ is a boundary term.
Since $2V(0)=\sum_{n\ge1}n^2u_ne^{inx}$, we have
$16|V(0)|^2=q_x^2+w_x^2$. Hence
\[
 \Lambda=24\int_0^\infty r|U|^2\dd r .
\]
Cauchy--Schwarz in the formula for $P_x$ gives the factor
$8^2/(4\cdot24)=2/3$. To bound the strain, it suffices to keep
the first unit interval. There $U$ is affine and
\[
 \int_0^1r|U(r)|^2\dd r
 \ge\min_{z\in\mathbb C}\int_0^1r|U(0)-rz|^2\dd r
 =\frac{|U(0)|^2}{18}.
\]
Now use $q=-2\Im U(0)$.
\end{proof}

\subsection{The trace at a base point}

Later we shall also need to recover a local integral of $w$ from
the pressure at a single point $B$. The difference quotient
\[
 L_B(s)=\frac{(u+if)(B+s)-(u+if)(B)}{s}=V_B(s)+iG_B(s),\qquad s\in\R,
\]
has $sG_B(s)=ms-\int_0^s w(B+x)\dd x$. At $s=0$ we use the
continuous value of $L_B$. Since $(e^{inz}-1)/z=i\int_0^n e^{i\xi z}\dd\xi$,
the analytic extension to the upper half-plane is
\begin{equation}\label{trace}
 L_B(z)=2i\int_0^\infty T_{\lceil\xi\rceil}(B)e^{i\xi z}\dd\xi,
 \qquad T_k(B)=\sum_{n\ge k}u_ne^{inB}.
\end{equation}
On $k-1<\xi\le k$ the weight $1+\xi$ is comparable to $2k-1$.
Plancherel gives $\|L_B\|_{H^{1/2}(\R)}\le C\sqrt{P(B)}$. For any
interval $I$ of length $\ell\le1$, Fourier Cauchy--Schwarz gives
\[
 \left|\frac1\ell\int_I L_B(s)\dd s\right|
 \le C\sqrt{P(B)\log(\mathrm e/\ell)} .
\]
Indeed the multiplier for the average is bounded in modulus by
$\min(1,2/(\ell|\xi|))$, whose square has integral $O(\log(\mathrm e/\ell))$
against $\dd\xi/(1+|\xi|)$.

\section{Expansion near a flat label}\label{flatsection}

Suppose that $w_0$ vanishes to all orders at $\alpha_*$. At a
distance $l$ from this label, any fixed power of $l^{-1}$ in a
bound for $J$ can be absorbed by the factor $w_0$ in~\eqref{flow}.
For $|I|\le2\pi$ the bound $\int_I J\dd\alpha\le2\pi$ controls
an average. To use it at a point, we shall estimate how narrow
a maximum of $J$ can be.

Restart the flow at a regular time, called zero, and work on a lift
of the circle. Fix
\[
 K=10(1+|m|),\qquad \tau=\frac1{100(1+m^2)} .
\]

\begin{lemma}\label{flatinterval}
Let $w_0$ and all its derivatives vanish at $\alpha_*$. There are
$l_0\in(0,1]$ and $C<\infty$, depending only on the starting data,
with the following property. Let $I$ be a closed interval of
length $0<l\le l_0$ with one endpoint at $\alpha_*$. Suppose the
solution is smooth on $[0,t]$, where $t\le\tau$, and at both
endpoints $\gamma$ of $I$ one has
\[
 q(s,X(s,\gamma))\ge2K\qquad(0\le s\le t).
\]
Then for all $\alpha\in I$ and $0\le s\le t$,
\[
 q(s,X(s,\alpha))\ge K,\qquad J(s,\alpha)\le C l^{-50},
 \qquad |w(s,X(s,\alpha))|\le C l^{250}.
\]
\end{lemma}

The other endpoint can be any particle. This freedom will let us
stop the estimate at the first time that the vorticity on a nearby
trajectory has magnitude one.

\begin{proof}
Assume for the moment that $q\ge K$ and $|w|\le1$ throughout the
moving interval. Both inequalities hold strictly at time zero for
small $l$, by the endpoint condition, continuity of $q_0$, and
Taylor's bound
\[
 \sup_I\big(|w_0|+|w_0'|+|w_0''|\big)\le C l^{300}.
\]
We shall first bound $J$ and then use this bound to improve both
inequalities. All constants are independent of $l$ and of the time
up to which the assumptions hold.

\paragraph{The Schwarzian derivative of the flow.}
At a fixed label $\alpha$ introduce a time variable
$\sigma(s)=\int_0^s J(v,\alpha)\dd v$. Write
\[
 a=q_x(s,X),\qquad b=w_x(s,X),\qquad
 F=\log J,\qquad S=F_{\alpha\alpha}-\tfrac12F_\alpha^2 .
\]
Thus $S$ is the Schwarzian derivative of $X$ in the label.
All label derivatives are taken at fixed physical time $s$.
Only after taking them do we apply
$\partial_\sigma=J^{-1}\partial_s$ along the particle.
Differentiating~\eqref{pressure} and~\eqref{flow} gives
\[
 D_t a=-P_x-wb,\qquad D_t b=wa,\qquad
 (F_\alpha)_\sigma=a,\qquad S_\sigma=Jq_{xx}.
\]
Here and below $D_t$ on a field denotes differentiation along the
trajectory. In $S_s$ the two terms containing $J F_\alpha q_x$
cancel. A second differentiation gives
\[
 S_{\sigma\sigma}=D_tq_{xx}+q q_{xx}
                 =-P_{xx}-b^2-ww_{xx}.
\]
From $w=w_0J$ along the flow we obtain
\[
 b=w_0'+w_0F_\alpha,\qquad
 Jw_{xx}=w_0''+w_0'F_\alpha+w_0F_{\alpha\alpha}.
\]
In particular the highest label derivative in $ww_{xx}$ can be
moved to the left, giving an oscillator with frequency $|w_0|$,
\begin{equation}\label{flatoscillator}
 \begin{aligned}
 S_{\sigma\sigma}+w_0^2S
    &=\tfrac12a^2-b^2-\Lambda+\tfrac12(w_0')^2-w_0w_0'',\\
 S(0)&=0,\qquad S_\sigma(0)=q_0''(\alpha).
 \end{aligned}
\end{equation}
The positive term $a^2/2$ is the one we must compare with
$\Lambda$. The comparison must leave a coefficient strictly below
$1/2$ on $F_\alpha^2$ in the resulting upper bound for $S$.

\paragraph{A weighted estimate along one particle.}
Fix a final time $s_f>0$ in the interval under consideration and set
$Z=\sigma(s_f)$, $r=Z-\sigma(s)$. In integrals in $r$ we evaluate
all fields along this particle at the corresponding time $s$.
Put
\[
 A(r)=-\int_r^Z a(v)\dd v,\qquad
 U=\int_0^Z r a^2\dd r,\quad B=\int_0^Z r b^2\dd r,\quad
 D=\int_0^Z r\Lambda\dd r.
\]
Then $A'=a$, $A(Z)=0$ and $A(0)=-F_\alpha(s_f,\alpha)$.
The weight $r$ is the time remaining in the oscillator when
$w_0=0$. The same weight will suffice for small $|w_0|Z$.

To use $|P_x|^2\le(2/3)P\Lambda$ we need a bound for the integral
of $r P A^2/J^2$. A positive comparison function is supplied by
the flow itself. Set
\[
 c(s)=\cos\bigl(|m|(s_f-s)/2\bigr),\qquad
 \phi(r)=\sqrt{J(s,\alpha)}\,c(s).
\]
We have $\phi>0$ and $\phi'\le0$ since $q>0$ and $c_s\ge0$.
In differentiating twice by $\partial_r=-J^{-1}\partial_s$ the
terms in $c_s$ cancel. Equation~\eqref{pressure} yields
\[
 \frac{\phi''}{\phi}
 =\frac1{J^2}\left(\frac{D_tq}{2}-\frac{q^2}{4}
                                 +\frac{c_{ss}}c\right)
 =-\frac{P+w^2/2}{2J^2}.
\]
Consequently $-2(r\phi')'\ge rP\phi/J^2$. Multiply by $A^2/\phi$
and integrate by parts. The factor $r$ at zero and $A(Z)=0$ at
the other end remove both boundary terms. We get
\begin{equation}\label{flatground}
 \int_0^Z r\frac P{J^2} A^2\dd r
 \le 2\int_0^Z r\left((A')^2-
              \left(A'-A\frac{\phi'}{\phi}\right)^2\right)\dd r
 \le 2U .
\end{equation}

Integrating $r(Aa)'$ and using $a_r=(P_x+wb)/J$ now gives
\[
 U=\tfrac12 F_\alpha(s_f,\alpha)^2
       -\int_0^Z r A\frac{P_x+wb}{J}\dd r .
\]
By Lemma~\ref{curv} and~\eqref{flatground} the absolute value of
the pressure term is at most $\sqrt{4UD/3}$. For the other term,
$|A(r)|^2\le U\log(Z/r)$, whence $\int_0^Z rA^2\dd r\le Z^2U/4$.
Although $Z$ may be large, the product
\[
 |w_0|Z=\int_0^{s_f}|w(s,X(s,\alpha))|\dd s\le 1/100
\]
is small. Since $w/J=w_0$, the remaining term costs at most
$\sqrt{UB}/200$. Young's inequality therefore gives
\[
 U\le \tfrac12F_\alpha(s_f,\alpha)^2+\tfrac25U+\tfrac56D
                                         +\tfrac1{400}(U+B).
\]
The coefficient of $F_\alpha^2$ in the bound for $U/2$ is now
strictly less than $1/2$. More precisely,
\begin{equation}\label{flatyoung}
 \tfrac12 U\le \frac{100}{239} F_\alpha(s_f,\alpha)^2
                         +\frac{500}{717}D+\frac{1}{478}B .
\end{equation}

\paragraph{How much room a large Jacobian requires.}
The solution of~\eqref{flatoscillator} at $\sigma=Z$ uses the
kernel $\sin(w_0r)/w_0$, with value $r$ for $w_0=0$. On $[0,Z]$
it lies between $0.99r$ and $r$. Thus the negative terms in the
forcing contribute at most $-0.99(B+D)$. Using~\eqref{flatyoung}
for the positive term and Taylor's bound for the initial data gives
\[
 S(s_f,\alpha)\le CZ+Cl^{600}Z^2
                 +0.43F_\alpha(s_f,\alpha)^2-0.28D .
\]
By~\eqref{curvature}, $D\ge\kappa K^2 Z^2/2$. For sufficiently
small $l$ this absorbs the quadratic term in $Z$ and leaves the
linear term bounded after completing the square. Since $s_f$ was
arbitrary, we have at each fixed physical time
\[
 F_{\alpha\alpha}\le C+0.93F_\alpha^2.
\]
We can now choose $p$ strictly between $0.93$ and one. Take
$p=49/50$ and set $Y=J^{-p}$. As $J\ge1$, we have $0<Y\le1$ and
\[
 Y_{\alpha\alpha}=pY(pF_\alpha^2-F_{\alpha\alpha})\ge-C .
\]

For any $\alpha\in I$, the farther endpoint is at distance
$d_0\ge l/2$. In the direction of that endpoint, comparison with
the chord bounds $Y$ at distance $d\le d_0$ by
\[
 (1-d/d_0)Y(\alpha)+d/d_0+Cd(d_0-d)\le Y(\alpha)+Cd/l.
\]
Thus $Y\le2Y(\alpha)$ on a segment of length $clY(\alpha)$.
On this segment $J$ is at least $2^{-1/p}J(\alpha)$. The image
of $I$ has length at most one period, so
\[
 2\pi\ge\int_I J\dd\alpha\ge clJ(\alpha)^{1-p}.
\]
Here the strict inequality $p<1$ is essential. We obtain
$J\le Cl^{-50}$, and consequently $|w|\le Cl^{250}$.

We shall also need the variation of $J$. The convex function
$Y+C(\alpha-\alpha_*)^2$ is uniformly bounded, hence has bounded
total variation on $I$. The same holds for $Y$. The chain rule gives
\begin{equation}\label{flatvariation}
 \int_I|J_\alpha|\dd\alpha
 \le C\sup_I J^{1+p}\le Cl^{-99}.
\end{equation}

\paragraph{Propagating the strain bound from the endpoints.}
We still have to rule out a fall of $q$ in the interior of $X(s,I)$.
For this purpose we seek a decreasing function of $q$ which is
close to a convex function of the physical coordinate. Write
\[
 \Theta=\int_0^s wb\dd v,\qquad
 E=\int_0^s J(a^2+b^2)\dd v,\qquad g=a+\Theta,
\]
with the integrals taken along each trajectory. Then
$\partial_s g=-P_x$, and
\begin{align*}
 \partial_s g_\alpha&=-JP_{xx},\\
 \partial_s\left(\frac{J(a^2+b^2)}q\right)
 &=J\left[\left(\frac12+\frac{P+(w^2-m^2)/2}{q^2}\right)
              (a^2+b^2)-\frac{2aP_x}q\right].
\end{align*}
Subtract $c_1=6/5$ times the second identity from the first.
By~\eqref{curvature} and $2c_1/3<1$,
\[
 \frac{2c_1|aP_x|}{q}\le\Lambda+\frac{c_1P(a^2+b^2)}{q^2}.
\]
The remaining coefficient of $J(a^2+b^2)$ is at most
$-(c_1-1)/2+c_1m^2/(2q^2)\le-1/20$, since $q\ge K$.
After integration we have
\begin{equation}\label{flatgradient}
 g_\alpha\le C+c_1 J(a^2+b^2)/q-\tfrac1{20}E.
\end{equation}
The negative term will control the difference between $g$ and $a$.
In fact $D_t b=wa$, so vector Cauchy--Schwarz gives
\[
 (b-w_0')^2+\Theta^2
 \le E\int_0^s w^2/J\dd v
 =E|w_0|\int_0^s|w|\dd v\le E|w_0| .
\]

Take $\nu=5/4>c_1$. On the physical interval $X(s,I)$ put
\[
 H_*=\frac{q^{1-\nu}}{\nu-1},\qquad
 G=-g/q^\nu,\qquad (H_*)_x=G+\Theta/q^\nu .
\]
Since $\partial_x=J^{-1}\partial_\alpha$ at fixed $s$,
\eqref{flatgradient} implies
\[
 G_x\ge-\frac CJ+\frac{E}{20Jq^\nu}
      +\frac{(\nu-c_1)a^2-c_1b^2+\nu\Theta a}{q^{\nu+1}}.
\]
Completing the square in $a$ bounds the last numerator below
by $-C((w_0')^2+|w_0|E)$. The term involving $E$ is absorbed by
the preceding positive term since $J|w_0|=|w|\le Cl^{250}$.
It follows that
\begin{equation}\label{flatG}
 G_x\ge-C/J-Cl^{600}.
\end{equation}

It remains to control the primitive of $\Theta/q^\nu$.
Using $b=w_0'+w_0F_\alpha$ and $JF_\alpha=J_\alpha$ gives
\[
 \Theta=w_0w_0'\sigma(s)+w_0^2\partial_\alpha\sigma(s),
\]
where $s$ is fixed in $\partial_\alpha\sigma$. We have
$\sup_I\sigma(s)\le Cl^{-50}$ and, by~\eqref{flatvariation},
$\int_I|\partial_\alpha\sigma(s)|\dd\alpha\le Cl^{-99}$.
Since $\dd x=J\dd\alpha$,
\[
 \int_{X(s,I)}|\Theta|\dd x
 \le Cl^{600}\big(l^{-50}+l^{-50}l^{-99}\big)\le Cl^{451}.
\]
Add to $G$ the primitive of $C/J+Cl^{600}$ starting at the left
endpoint. By~\eqref{flatG} the result is nondecreasing, and the
added term is at most $Cl$ since $\int_{X(s,I)}J^{-1}\dd x=l$.
Integrating once more on an interval of length at most $2\pi$
shows that $H_*$ is within $Cl$ in supremum norm of a convex
function. The endpoint bounds now give
\[
 \sup_{X(s,I)} H_*
 \le\frac{(2K)^{1-\nu}}{\nu-1}+Cl
 <\frac{(3K/2)^{1-\nu}}{\nu-1}
\]
for all sufficiently small $l$. Thus $q>3K/2$ and
$|w|\le Cl^{250}<1/2$ after one choice of $l_0$. By continuity
the two initial assumptions hold throughout $[0,t]$.
\end{proof}

\section{Reduction to finitely many expanding zeros}\label{reduction}

Suppose that the maximal forward lifespan has a finite endpoint.
Restart the flow at a regular time so close to that endpoint that
the remaining interval $[0,T)$ satisfies
\[
 0<T<\min\{\tau,1/(100K)\}.
\]
Here $K$ and $\tau$ are as in Section~\ref{flatsection}.
From now on $w_0,q_0$ and the labels of $X$ refer to this fixed
restart. We write $A\la B$ for $A\le CB$ and $A\asymp B$ for
the two opposite bounds. Constants in the a priori estimates may
depend on the starting profile and on the finite set and uniform
bound supplied by Lemma~\ref{omit}. They are independent of the
test time $t<T$. Estimates used only to justify limits on a compact
interval of smooth existence may depend on that interval. We mark
such dependence by a subscript $*$ when it matters.

\subsection{Where unbounded vorticity could occur}

At each fixed zero label the vorticity is identically zero.
The relevant question concerns a whole neighborhood of the label
and all times up to $T$.

\begin{lemma}\label{omit}
There is a finite set $\Act$ of isolated zeros of $w_0$ with
\[
 q(s,X(s,\alpha))\ge2K\qquad(\alpha\in\Act,\ 0\le s<T).
\]
On the union of the sign arcs with neither endpoint in $\Act$,
the vorticity is uniformly bounded throughout $[0,T)$.
\end{lemma}
\begin{proof}
Call a label exceptional if every open neighborhood $U$ of it
satisfies
\[
 \sup_{\beta\in U,\ 0\le s<T}|w(s,X(s,\beta))|=\infty .
\]
The exceptional set is closed. We first exclude all points where
$w_0\ne0$. Put $a=|m|/2$, $c(s)=\cos(as)$ and $\rho=\tan(as)/a$,
with $\rho=s$ if $a=0$. In~\eqref{pressure} write
$J^{-1/2}=c(s)Y_0(\rho)$. Since $\rho'=c^{-2}$,
\[
 Y_0''=\frac{w_0^2}{4Y_0^3}+\frac{c^4}2P(s,X)Y_0,\qquad
 Y_0(0)=1,\qquad Y_0'(0)=-q_0/2 .
\]
The function $Y_0$ is convex. During its initial decrease, if any,
\[
 \frac{d}{d\rho}\left((Y_0')^2+\frac{w_0^2}{4Y_0^2}\right)
 =c^4P(s,X)Y_0Y_0'\le0 .
\]
Thus wherever $w_0\ne0$ we have
$Y_0\ge |w_0|/(w_0^2+q_0^2)^{1/2}$ throughout the interval.
This lower bound is uniform on a neighborhood of each such label.
As $c$ stays bounded away from zero, $w=w_0/(cY_0)^2$ stays
bounded on that neighborhood.

Next write $Q(s)=q(s,X(s,\alpha))$ on any trajectory. By
\eqref{pressure}, $Q'\le(Q^2+m^2)/2$. If $Q(s_0)\le2K$ at some
$s_0<T$, then $Q(s_0)<3K$ throughout a neighborhood of the label.
On any of these trajectories a passage from $3K$ to $4K$ would
take at least $2K/(16K^2+m^2)>T$. Consequently $Q<4K$ on the
remaining interval, and $J(s)\le J(s_0)e^{4KT}$ there.
The solution is smooth up to $s_0$, so this label cannot be
exceptional. Every exceptional label therefore has $Q>2K$ for
the whole interval.

Suppose an exceptional label $\alpha_*$ is flat. Choose
$\beta_j\to\alpha_*$ with vorticity of magnitude greater than
one at some time on each trajectory. For large $j$ the initial
magnitudes are less than one and $q_0(\beta_j)>2K$. Let $s_j<T$
be the first time the magnitude reaches one. Apply
Lemma~\ref{flatinterval} between $\alpha_*$ and $\beta_j$ up to
$s_j$ or the first time the strain at $\beta_j$ falls to $2K$,
whichever comes first. Up to that time the magnitude is at most
$C|\beta_j-\alpha_*|^{250}$. If the strain reaches $2K$ first,
the same passage estimate bounds any subsequent amplification by
$e^{4KT}$. Thus in either case
\[
 1=|w(s_j,X(s_j,\beta_j))|
 \le Ce^{4KT}|\beta_j-\alpha_*|^{250},
\]
which is impossible.

By Taylor's theorem every accumulation point of zeros is flat.
The closed exceptional set on the circle therefore consists of
finitely many isolated zeros. Take it for $\Act$. Each such zero
together with its two incident sign arcs is open in the label
circle. The complement of the union of these open sets is compact
and contains no exceptional label. A finite cover by neighborhoods
of bounded vorticity gives the asserted uniform bound.
\end{proof}

If $\Act$ is empty, the logarithmic estimate~\eqref{logcont}
below gives continuation. Henceforth assume
$\Act\ne\varnothing$. We call its members active zeros and follow
them by the flow. Lemma~\ref{omit} gives no bound on the strain
at an inactive zero.

\paragraph{Strain at earlier times.}
At a moving zero $z(s)=X(s,z_0)$ write $q_z(s)=q(s,z(s))$ and
likewise for $P_z$. At every such zero,
\begin{equation}\label{ric}
 q_z'=\tfrac12(q_z^2+m^2)-P_z .
\end{equation}
If $Q=q_z\ge1$ on $[v,s]$, then
\begin{equation}\label{back}
 Q(v)\ge\frac{Q(s)}{1+(s-v)Q(s)/2}-\frac{m^2}2(s-v).
\end{equation}
Indeed set $A(b)=Q(s-b)$ and $B(b)=Q(s)/(1+bQ(s)/2)$. The
difference starts at zero and satisfies
\[
 (A-B)'+\tfrac12(A+B)(A-B)=P_z(s-b)-m^2/2 .
\]
The coefficient of $A-B$ is nonnegative, so $A-B\ge-m^2b/2$.
For $s-v\le\tau$ the lower bound in~\eqref{back} is at least
half its first term. Integration gives
\[
 \int_v^s Q(\theta)\dd\theta
 \ge 2\log(1+(s-v)Q(s)/2)-m^2\tau^2/4 .
\]
In particular, whenever $Q(s)>2$, we have $Q>1$ on $[0,s]$.
Otherwise the passage from one to two would take at least
$2/(4+m^2)>T$. This observation will also apply to inactive zeros.

\subsection{Principal arcs and retained zeros}\label{selection}

Call a sign arc principal if at least one of its endpoints is
active. The other arcs will be called omitted. There are at most
$2|\Act|$ principal arcs, even when infinitely many arcs are omitted.
We adapt the choice of centers in~\cite[Section~3]{S4} to this
situation.

Read the principal arcs in cyclic order. When consecutive entries
have opposite signs, retain one zero in the closed gap between
them, for example the right endpoint of the first arc. Give it
orientation $\alpha_z=1$ for a change from negative to positive
and $\alpha_z=-1$ for the reverse change. Set $\alpha_z=0$
elsewhere. A gap may consist of a single zero, contain an interval
of zeros, or include infinitely many omitted arcs. Thus
$\alpha_z$ records the transition between the two principal arcs
even when $z$ has no local crossing orientation $\sigma_z$.

Write $\Sel$ for the retained zeros of orientation $1$. Full
signed moments will be taken at the points of
\[
 \Centers=\Sel\cup\Act
\]
without repetitions. Only the centers in $\Sel$ will carry the
one-sided moments used in the final estimate.

Two facts explain this choice. For any two principal points
$x<y$ on the lift, telescoping the changes of sign gives
\[
 \sum_{\substack{x<z<y\\z\ \mathrm{retained}}}\alpha_z
   =\tfrac12\big(\sg w(y)-\sg w(x)\big).
\]
If all principal arcs have the same sign, the sum is empty.
Otherwise the retained orientations alternate. Each open interval
between consecutive retained zeros contains a nonempty run of
principal arcs, all of the sign prescribed at its left endpoint.
Its closure contains an active endpoint of one of those arcs.
Consequently two principal points of equal sign in distinct such
intervals have an active zero between them, since a whole run
of principal arcs of the opposite sign intervenes.

Only the active labels require a positive initial separation from
the rest of the zero set. This follows from Lemma~\ref{omit}.
We denote the full transported zero set by $Z$ and its isolated
downward crossings by $Z_-$. Sums weighted by $s_z$ need only
include the countably many simple zeros.

\subsection{A quadratic identity on a ray}\label{quadratic}

The ordered integral in the next section and the one-sided moments
lead to the same form on logarithmic scales. We give the calculation
on one ray, including the finite part at the diagonal. Put
\[
 k(b)=\frac{\cosh(b/2)}{4\sinh^2(b/2)},\qquad
 \D(F)=\iint_{\R^2}(F(t)-F(v))^2 k(t-v)\dd t\dd v .
\]
For a compactly supported real Lipschitz function $n$ on $[0,\infty)$
with $n(0)=0$, extend $-n$ by zero to the negative ray. Set
$g=H_{\R}(-n)$, with kernel $1/(\pi x)$, and $U(x)=\int_0^x g$.
Then
\begin{equation}\label{oneside}
 2\pi\int_0^\infty \frac{n(x)}{x^2}\big(g(x)-U(x)/x\big)\dd x
 =-\D(F),\qquad F(\log x)=x^{-3/2}\int_0^x n .
\end{equation}

\paragraph{The mixed derivative.}
First take $n$ smooth with support away from zero. Insert the
Hilbert kernel and its primitive. The left side is the integral
over the positive quadrant of
\[
 -\frac{2n(x)n(y)}{x^2}
 \left(\frac1{x-y}-\frac1x\log\frac{|x-y|}{y}\right)
\]
with a principal value at the pole. Symmetrize in $x,y$ before
making the inversion $r=1/x$, $s=1/y$. The pole cancels since
$(x^{-2}-y^{-2})/(y-x)=(x+y)/(x^2y^2)$. Writing
$\rho(r)=n(1/r)/r^2$ and $a(r)=\int_r^\infty\rho$, the resulting
kernel against $\rho(r)\rho(s)\dd r\dd s$ is
\[
 K_{\rm ray}(r,s)=rs(r+s)+r^3\log\frac{|r-s|}r
                         +s^3\log\frac{|r-s|}s .
\]
Its mixed derivative is
\[
 \partial_r\partial_sK_{\rm ray}=rs(r+s)\fp\frac1{(r-s)^2}.
\]
Here $\fp(1/b^2)=-(\pv(1/b))'$ means that after deleting
$|b|\le\eta$ we subtract $2/\eta$ times the test function at zero.
Indeed the logarithmic terms give
$(r^3+s^3)\fp(1/(r-s)^2)-3(r+s)$, and the polynomial adds $2(r+s)$.

To integrate by parts twice, first cut $a$ off at the origin.
Let $a_\epsilon(r)=\chi(r/\epsilon)a(r)$, with $\chi$ smooth,
zero below one and one above two. Then $-a_\epsilon'$ differs
from $\rho$ only by a function of size $O(1/\epsilon)$ on
$[\epsilon,2\epsilon]$ for small $\epsilon$. Its product with
$\rho$ contributes $O(\epsilon)$ since $K_{\rm ray}$ vanishes on
the axes away from the corner. The product of two such errors
contributes $O(\epsilon^3)$ by scaling both variables and using
the local integrability of the logarithm. Thus on the density side
we recover the original form as $\epsilon\downarrow0$.

\paragraph{The finite part of a row.}
For the moment keep the cutoff and write $t=\log r$, $v=\log s$,
$A(t)=r^{3/2}a_\epsilon(r)$. After the two integrations by parts
the kernel acting on $A(t)A(v)$ off the diagonal is
\[
 \frac{\sqrt{rs}(r+s)}{(r-s)^2}=2k(t-v).
\]
The diagonal subtraction in the original variables is
$4\int_0^\infty r^3 a_\epsilon(r)^2\dd r/\eta$, or equivalently
$4\int_\R r A(t)^2\dd t/\eta$. To see exactly what remains,
integrate one row using the primitive $-1/(2\sinh(b/2))$ of $k(b)$,
\[
 \int_{|r-s|>\eta} k(t-v)\dd v
 =\frac r\eta\left(\sqrt{(1-\eta/r)_+}+\sqrt{1+\eta/r}\right).
\]
After subtracting $2r/\eta$, the remainder is
$O(\min(1,\eta/r))$. It tends to zero against $A(t)^2\dd t$ by
dominated convergence. The cutoff is symmetric in $r,s$, so
writing $2A(t)A(v)=A(t)^2+A(v)^2-(A(t)-A(v))^2$ leaves precisely
$-\D(A)$.

As $\epsilon\downarrow0$, $A(t)$ converges in $H^1(\R)$ to
$r^{3/2}a(r)=F(-t)$, since the discarded tail and its logarithmic
derivative are $O(r^{3/2})$ near zero. The form is continuous in
$H^1$ by
\[
 \|A(\cdot+b)-A\|_2\le\min(2\|A\|_2,|b|\|A'\|_2).
\]
Reflection leaves $\D$ unchanged. This proves~\eqref{oneside}
for the smooth densities considered so far.

Finally, cut a general $n$ off near zero and mollify on a smaller
scale. The approximants have a common compact support bound and
a uniform Lipschitz bound. Their profiles and log derivatives are
$O(\sqrt x)$ at zero and $O(x^{-3/2})$ at infinity, giving
convergence in $H^1$ of the profiles. Uniform convergence with
a common Lipschitz bound gives convergence in each $C^\nu$,
$0<\nu<1$. The Hilbert transforms converge locally in the same
spaces. Thus $|g(x)-U(x)/x|\le C_\nu x^\nu$ near
zero, uniformly in the approximation. This is integrable against
$|n(x)|/x^2$, which completes the passage to the limit.

\section{An ordered interaction on the universal cover}\label{orderedsection}

Positive strain at a zero can come from positive vorticity on its left
or negative vorticity on its right. How much of one sign can approach
the zero in the presence of the other? We pair each positive value
with every negative value to its right on the lift. The resulting
interaction has a useful sign after differentiation. Its only
divergence comes from pairs straddling simple downward crossings.

We adapt the ordered interaction of~\cite[Section~4]{S4} to an
arbitrary zero set. It will be important to vary the density in the
interaction while keeping the flow fixed. Let $v$ be a smooth
periodic function satisfying $D_t v=qv$ on an interval of time, with
$u$ and $q$ given by the solution $w$. Write
\[
 p=v_+,\quad n=(-v)_+,\quad
 M=1+\int_\T|w|,\quad M_v=1+\int_\T|v|,\quad
 m_v=\frac1{2\pi}\int_\T v .
\]
Let $Z_-^v$ consist of the points $a$ at which a positive arc of
$v$ ends and a negative arc begins. The two arcs must meet at $a$.
Since $D_tv_x=vq_x$, the numbers $\gam_a=|v_x(a)|$ are constant
along these trajectories. We count each crossing once per period.

For a linear crossing of slope $-\gam$, the pairs at distance $r$
that straddle the crossing have total weight
$\gam^2\int_0^r b(r-b)\dd b=\gam^2r^3/6$. This accounts for the
subtraction in
\begin{equation}\label{pair}
 \calE=\lim_{\eta\downarrow0}\left[
 \int_\T p(x)\int_\eta^\infty\frac{n(x+r)}{r^4}\dd r\dd x
 -\frac16\sum_{a\in Z_-^v}\gam_a^2\log(1/\eta)\right].
\end{equation}
To measure the dissipation of $\calE$, put
\begin{gather*}
 F_y(\log r)=r^{-5/2}\int_0^r p(y-b)\dd b,\qquad
 G_x(\log r)=r^{-5/2}\int_0^r n(x+b)\dd b,\\
 \mathcal B=\int_\T n(y)\D(F_y)\dd y
             +\int_\T p(x)\D(G_x)\dd x .
\end{gather*}
Here $\D$ is the quadratic form of Section~\ref{quadratic}.
We need each profile only where its outer weight is positive.

For a strain $Q$ define the difference
\[
 [Q]_{x,y}=Q(x)+Q(y)-\frac{2}{y-x}\int_x^y Q(b)\dd b .
\]
It vanishes for affine $Q$. Write $e=w-v$ and $Q_e=He$. Thus $q=Hv+Q_e$.

\begin{lemma}\label{ordered}
The finite part \eqref{pair} exists. On every interval of smooth
transport one has
\begin{align*}
 \calE'+\frac2\pi\mathcal B
 &\le \frac16\sum_{a\in Z_-^v}\gam_a^2q_a+\mathcal E_{\rm err},\\
 \mathcal E_{\rm err}
 &=2\int_\T p(x)\int_0^\infty
       \frac{n(x+r)}{r^4}[Q_e]_{x,x+r}\dd r\dd x .
\end{align*}
Moreover $M_v^3\le C(1+\mathcal B)$, where $C$ depends only on an
upper bound for $|m_v|$.
\end{lemma}

\begin{proof}
\emph{The flux at zero separation.}
In this proof $O_*$ allows dependence on smooth norms on a compact
interval of transport. First we show that
\begin{equation}\label{weightedflux}
 \int_\T \psi(x)p(x)n(x+r)\dd x
 =\frac{r^3}6\sum_{a\in Z_-^v}\psi(a)\gam_a^2+O_*(r^4)
\end{equation}
uniformly for $\psi$ in a bounded subset of $C^1$. Put
$B=\|v_{xx}\|_\infty$. A simple zero with outgoing arc of length
$b$ has slope magnitude at most $Bb$ by Rolle's theorem.
The outgoing arcs are disjoint, so $\sum_a\gam_a\le 2\pi B$.

For a given $r$, each crossing with $\gam_a>4Br$ is the only zero
within distance $2r$ of $a$. Its contribution on $(a-r,a)$ is
\[
 \frac16\psi(a)\gam_a^2r^3+
 O\big(\|\psi\|_{C^1}(\gam_a B+\gam_a^2)r^4\big)
\]
by Taylor's formula. The intervals used here are disjoint.
Every remaining pair with positive weight straddles a zero, and
no such zero has slope magnitude greater than $4Br$. A larger
slope would force a unique crossing with the downward orientation.
Taylor's formula now bounds both factors by $CB r^2$.
Finally $\sum_{\gam_a\le4Br}\gam_a^2\le4Br\sum_a\gam_a$.
This proves \eqref{weightedflux}, with a remainder bounded by
$C\|\psi\|_{C^1}B^2r^4$. Taking $\psi=1$ proves existence of
\eqref{pair}.

In material coordinates each of the two densities and each of the
two volume elements contributes a factor of the Jacobian.
Differentiating the integral restricted to $y-x>\eta$ therefore
gives the multiplier $2[q]_{x,y}$ in the interior. The moving
restriction gives the boundary term
\[
 \int_\T p(x)n(x+\eta)\frac{u(x+\eta)-u(x)}{\eta^4}\dd x
 \longrightarrow \frac16\sum_a\gam_a^2q_a
\]
by \eqref{weightedflux}. The subtraction is constant in time.
We split $q=Hp-Hn+Q_e$ only in the interior, keeping the full
strain in the boundary term.

For each of the three strains the bracket is $O_*(r^{1/2})$ at
small $r$. Indeed $p,n$ are Lipschitz and the Hilbert transform
preserves $C^{1/2}$. After integration in $x$, the absolute
integrands are $O_*(r^{-1/2})$ near zero by \eqref{weightedflux},
and $O_*(r^{-4})$ at infinity. These bounds allow us to integrate
the truncated identity in time and pass to the limit. They also
give continuity of the limiting terms. The term with $Q_e$ is
precisely $\mathcal E_{\rm err}$.

\emph{Sources outside the pair.}
The partial fractions of the cotangent give
\[
 [Hv]_{x,y}=\frac1\pi\pv\int_\R v(z)
 \left(\frac1{x-z}+\frac1{y-z}
       -\frac2{y-x}\log\left|\frac{y-z}{x-z}\right|\right)\dd z .
\]
The principal values are taken at the two poles. The combined
kernel decays cubically at infinity, so we may sum its translates
before integration. A constant source gives zero.

A positive source at $z>y$ contributes a nonpositive bracket by
concavity of $1/(\cdot-z)$ on $[x,y]$. A negative source at $z<x$
has the same effect by reflection. To separate these terms, let
$r=y-x$ and put $z=y+b$, $b>0$. The kernel in parentheses is
bounded in absolute value by $C/b$ for $b\le r$ and $Cr^2/b^3$
for $b>r$. Where $n(y)>0$ we have $p(y+b)\le C_*\min(b,1)$.
Integration in $b$ costs $O_*(r)$ if $r\le1$ and
$O_*(1+\log r)$ otherwise. Thus these terms are absolutely
integrable with the pair weight, also after reflection.

\emph{The two positive factors.}
For the remaining positive sources fix $y$ modulo the period with
$n(y)>0$, and put $s=y-z>0$ and $\phi(r)=p(y-r)$. The function
$\phi$ vanishes on some interval $(0,d_y)$. The kernel before
symmetrization, apart from the factor $2n(y)/\pi$, is
\[
 A(r,s)=r^{-4}\left(\frac1{s-r}+\frac1s
                 -\frac2r\log\frac{s}{|r-s|}\right).
\]
Symmetrizing gives $n(y)/\pi$ times the quadratic form on $\phi$
with kernel
\begin{align*}
 K(r,s)&=A(r,s)+A(s,r)\\
 &=\frac{r^{-4}-s^{-4}}{s-r}+\frac{r^{-4}}s+\frac{s^{-4}}r\\
 &\hspace{1em}-2r^{-5}\log\frac{s}{|r-s|}
              -2s^{-5}\log\frac{r}{|r-s|}.
\end{align*}

To justify this step, restrict both variables to $(0,N)$ and
delete $|r-s|<\delta$. At the pole subtract $\phi(r)$ from
$\phi(s)$. The difference quotient is bounded. The integral of
the constant part is bounded by
$C_{N,y}(1+|\log(N-r)|)$ on $r\ge d_y$, uniformly as
$\delta\downarrow0$. This recovers the iterated principal value.
The omitted region $r<N<s$ contributes $o(1)$ for this fixed $y$.
Indeed $|A|\le Cr^{-2}s^{-3}$ for $s\ge2r$, and on
$r<N<s<2r$ dilation by $N$ gives an integral of order $N^{-3}$.
The pole $1/(s-r)$ and the logarithm are both integrable across
this corner. The part $r>N$ of the original iterated integral
tends to zero by the bracket and exterior estimates.
For the symmetric integral we have
\[
 |K(r,s)|\le
 \begin{cases}
 C r^{-3}s^{-2},&s\ge2r,\\
 C r^{-5}(1+|\log(|r-s|/r)|),&r/2<s<2r .
 \end{cases}
\]
These bounds and symmetry give absolute convergence against
$\phi(r)\phi(s)$.

\emph{The sign of the quadratic form.}
In distributions on the open quadrant,
\begin{equation}\label{Kxy}
 K_{rs}=\frac{2(r+s)}{r^3s^3}\fp\frac1{(r-s)^2}.
\end{equation}
The divided difference is smooth across the diagonal.
Differentiating the logarithms gives the double pole with
coefficient $2(r^{-5}+s^{-5})$. The remaining terms sum to
$-2(r+s)(r^2+rs+s^2)/(r^5s^5)$. The identity
\[
 r^{-5}+s^{-5}-\frac{r+s}{r^3s^3}
 =\frac{(r-s)^2(r+s)(r^2+rs+s^2)}{r^5s^5}
\]
gives the cancellation also on the diagonal, since
$(r-s)^2\fp(1/(r-s)^2)=1$.

Integrate by parts in both variables using
$\int_0^r\phi(b)\dd b=r^{5/2}F_y(\log r)$. First cut off this
primitive smoothly at large radius by dilation and approximate by
smooth functions away from zero. Its derivative stays bounded
because the primitive grows at most linearly. The kernel bounds
just proved give convergence on the density side. On the other
side the profiles converge in $H^1(\R)$ in the log variable,
since both $F_y$ and its derivative are $O_*(r^{-3/2})$ at
infinity. The form $\D$ is continuous there by the translation
estimate $\|F(\cdot+h)-F\|_2\le |h|\|F'\|_2$ for small $h$.

In the variables $\log r,\log s$ the transformed kernel is $4k$,
with diagonal subtraction $(8/\eta)\int_0^\infty F_y(\log r)^2\dd r$.
As in Section~\ref{quadratic}, each row of $k$ integrated over
$|r-s|>\eta$ differs from $2r/\eta$ by $O(\min(1,\eta/r))$.
Dominated convergence against $F_y(\log r)^2\dd\log r$ and
symmetry therefore give
\[
 \iint_{(0,\infty)^2}\phi(r)\phi(s)K(r,s)\dd r\dd s
 =-2\D(F_y).
\]
Only now do we integrate in $y$. The complete bracket and the
exterior term already have integrable bounds, so their difference
controls the integral of $n(y)\D(F_y)$ without any uniform lower
bound on $d_y$. Reflection and reversal of sign give the other
term $-2\D(G_x)$ with weight $p(x)/\pi$. This proves the
differential inequality.

\emph{Control of the mass.}
Let $m_+=\int_\T p$ and $m_-=\int_\T n$. For $2\pi\le r\le4\pi$
we have $F_y(\log r)\ge m_+/(4\pi)^{5/2}$. For
$32\pi\le r\le34\pi$ we have
$F_y(\log r)\le17m_+/(32\pi)^{5/2}$. The difference of these
bounds is a positive multiple of $m_+$. Comparing the two
intervals in $\D$ gives $\mathcal B\gtrsim m_-m_+^2$.
If $M_v-1\ge4\pi|m_v|$, both masses are at least $(M_v-1)/4$.
In the other case the mean bounds $M_v$ directly.
\end{proof}

\section{Fisher information and the cost of expansion}\label{budgets}

Lemma~\ref{ordered} turns a bound on the flux into a bound on the
mass. To estimate the flux in turn, we shall test the vorticity
on a short material interval about a zero. The transported
profile preserves its slope at the zero. A bound on the distortion
of the flow tells us how far the linear approximation extends.
We first obtain a rough distortion estimate directly from the
Fisher information.

\subsection{The finite part on a countable family of arcs}

On a sign arc the Fisher density is $4|(\sqrt{|w|})_x|^2$.
At a simple endpoint $z$ it is asymptotic to $s_z/|x-z|$.
On each arc delete a length $\eta$ at each end and subtract
$s_z\log(1/\eta)$ for each endpoint $z$ before taking the limit.
We use $\fp$ for this prescription, with the appropriate signed
coefficient for other logarithmic singularities. Set the density
to zero on $Z$. We define $\F$ by summing the arc finite parts,
counting both sides of every simple zero. Thus the total
coefficient of the logarithm is $2\sum_z s_z$.

With $\|w\|_{H^3}^2=\|w\|_2^2+\|w_{xxx}\|_2^2$, put
\begin{align}
 \sH&=K_0+\|w\|_{H^3},&
 \F&=\fp\int_\T\frac{w_x^2}{|w|}\dd x,\nonumber\\
 Y&=1+M+\F+K_1\log\sH,&
 R(t)&=\max\left\{\mathrm e,\sup_{0\le s\le t}Y(s)\right\}.
 \label{running}
\end{align}
Here $K_0,K_1$ are sufficiently large constants fixed by the
starting data. For $0\le s\le t<T$ we write $R=R(t)$ and
$L=\log(\mathrm e R)$. A power $L^C$ always has an exponent independent
of $t$.

The sums over zeros use the conserved slopes. Specifically,
\begin{equation}\label{slopes}
 \sum_{s_z>0}\sqrt{s_z}<\infty,\qquad
 \sum_{s_z>0}s_z(1+|\log s_z|)<\infty .
\end{equation}
At time zero let $d_-,d_+$ be the lengths of the arcs incident
to a simple zero. The divided difference of $w_0$ at this zero
and its two neighbors on the lift, with the central node repeated,
gives $s_z\le\|w_0'''\|_\infty d_-d_+/6$. Now
$2\sqrt{d_-d_+}\le d_-+d_+$, and each arc occurs at most twice.
The second assertion follows from the first since the slopes
are bounded.

\begin{lemma}\label{budget}
The sum defining $\F$ converges absolutely at every regular time.
With $W=\|w\|_\infty$ one has
\begin{equation}\label{element}
 \begin{aligned}
 M+\log\sH&\la Y,& W+\|w_x\|_1&\la\sqrt{MY},\\
 \|w_x\|_2&\la 1+\sqrt{WY},&
 \|q\|_\infty&\la(1+W)L .
 \end{aligned}
\end{equation}
At any zero $z$, for $0<|x|\le1/4$,
\begin{equation}\label{mod}
 |w(z+x)|\la R|x|,\qquad
 |q(z+x)-q(z)|\la R|x|\log(\mathrm e/|x|).
\end{equation}
\end{lemma}

\begin{proof}
Set $k_z=\sH^{-4}\min(1,s_z)$ at every zero, deleting a strip
only when $s_z>0$. In that case, since
$\|w_{xx}\|_\infty\le C\sH$, every other zero on the lift is at
distance at least $s_z/(C\sH)>4k_z$ for large $K_0$.
The strips $|x-z|<k_z$ are therefore disjoint. Inside each,
\[
 |w(z+x)|=s_z|x|+O(\sH x^2),\qquad
 \frac{w_x^2}{|w|}(z+x)=\frac{s_z}{|x|}+O(\sH).
\]
The constants are uniform since $\sH k_z/s_z\le\sH^{-3}$.
The finite part on either half of a strip is
$s_z\log k_z+O(\sH k_z)$. The sum of their absolute values
is $O(1+\log\sH)$ by \eqref{slopes}.

To bound the integral off the strips, consider $g=|w|$ in an
arc and put $D_0=C\sH\ge\sup|g''|$. At a point with $G=|g'|>0$
let $r$ be the distance to the endpoint $z$ in the direction
of initial decrease. If $G\le D_0r$, Taylor's upper bound at
distance $G/D_0$ and nonnegativity imply $g\ge G^2/(2D_0)$.
If $G>D_0r$, use the same upper bound at the endpoint to get
$g\ge Gr/2$, and use $G\le s_z+D_0r$. In both cases
\[
 \frac{G^2}{g}\le 2D_0+\frac{2s_z}{r}.
\]
The second term vanishes at a degenerate endpoint. Its integral
off the strips, summed over the arcs, is at most
$C\sum_{s_z>0}s_z(1+|\log k_z|)$. This proves absolute convergence
and bounds $\F$ from above on every compact regular time interval.
In particular $R(t)$ is finite there.

Let $I$ be a sign arc with endpoints $z,z'$ and write $I^*$ for
the part outside the strips. Put
\[
 R_I=s_z+s_{z'}+\int_{I^*}\frac{w_x^2}{|w|}\dd x .
\]
Since the strip terms cost at most $C(1+\log\sH)$, choosing
$K_1$ large gives $Y\ge1$ and $M+\log\sH+\sum_I R_I\le CY$.
We also have
\begin{equation}\label{arcwise}
 |w(x)|\le C R_I\dist(x,\partial I),\qquad x\in I .
\end{equation}
Indeed, starting at the nearer endpoint or the edge of its strip,
integrate the derivative of $\sqrt{|w|}$ and apply
Cauchy--Schwarz. The starting value at the edge is bounded by
$C\sqrt{s_z k_z}$ for the corresponding endpoint. Inside the
strip use Taylor's formula.

Off the strips, Cauchy--Schwarz gives an $L^1$ bound of order
$\sqrt{MY}$ for $w_x$, and multiplication of the density by
$|w|$ gives an $L^2$ bound of order $\sqrt{WY}$. On the strips
$|w_x|\le C$ by slope conservation and the choice of $k_z$.
Integration from a zero gives the estimate for $W$.
To bound $q$, split its Hilbert integral at $R^{-4}$.
The inner part costs $C R^{-2}\|w_x\|_2$ by subtraction of the
central value, and the outer part costs $CWL$.

The first bound of \eqref{mod} follows from \eqref{arcwise},
even with $Y$ in place of $R$. For the second put $r=|x|$.
On the ball of radius $4r$ about $z$,
$\int |w_x|^2\le CR^2r$ by the same multiplication of the
Fisher density off the strips and the derivative bound inside.
On $|b-z|\le 2r$, subtract the central value in each Hilbert
integral. The resulting terms cost $CRr$ by Cauchy--Schwarz.
For the displaced center the constant term costs the same, since
the two distances to the ends are $r$ and $3r$. Outside this
interval use the difference of the kernels, bounded by
$Cr/\dist_\T(b,z)^2$, and $|w(b)|\le CR\dist_\T(b,z)$.
This gives the logarithm in \eqref{mod}.
\end{proof}

\subsection{A material interval at an active zero}\label{intervals}

Fix $0<t<T$ and take $R=R(t)$ larger than a fixed threshold.
A bounded $R$ already bounds $\sH$. We use this single value of
$R$ throughout $[0,t]$, including in the definition of $v$.

At an active zero $z=X(s,z_0)$ put $J_z(s)=J(s,z_0)$ and
$Q=q_z$. Then $J_z$ is nondecreasing. Since $Q\ge1$,
\eqref{ric} gives $(\log Q)'\le Q/2+m^2/2$. Integrating and
using the Hilbert integral at $z$ with \eqref{mod} gives
\begin{equation}\label{Jbound}
 J_z(s)\ge c Q(s)^2,\qquad 1\le Q(s)\le CR .
\end{equation}
The lower bound uses only an upper bound for $Q(0)$, the mean
and the length of the time interval.

Choose $a>0$ so small that the initial neighborhoods of radius
$64a/R$ around active labels are disjoint and contain no other
zeros. Begin with $\ell_z=a/R$, put $d_z(s)=\ell_z J_z(s)$ and
keep the label radius $\ell_z$ fixed until either
\begin{equation}\label{triggers}
 d_z=L^{-2}
 \quad\text{or}\quad
 \max_{|\xi|\le32\ell_z}
 \left|\log\frac{J(s,z_0+\xi)}{J_z(s)}\right|=\log 2 .
\end{equation}
Halve $\ell_z$ until both quantities lie strictly below their
thresholds, and repeat the construction. We take the values after
any updates at a given time. Positivity and uniform continuity of
$J$ on the compact regular interval imply that only finitely many
halvings occur. By nesting, the current interval satisfies
\[
 \frac12\le \frac{J(v',z_0+\xi)}{J_z(v')}\le2
 \quad (|\xi|\le 32\ell_z(s),\ 0\le v'\le s).
\]
Its image at time $s$ extends at least $16d_z(s)$ to each side
of $z$. We will use this construction twice, with successively
better bounds on the variation of the strain.

\begin{lemma}\label{transfer}
Let $0<h\le L^{-2}$ and $h/J_z(s)\le a/R$.
If every label $\beta$ ending within distance $h$ of $z$ satisfies
\begin{equation}\label{good}
 \int_0^s|q(v',X(v',\beta))-q_z(v')|\dd v'\le\log(5/4),
\end{equation}
then $d_z(s)\ge h/200$.
\end{lemma}
\begin{proof}
For these labels the Jacobian ratios lie in $[4/5,5/4]$ at
every earlier time. The preimage of the final interval therefore
contains $|\xi|\le h/(2J_z(s))$. A candidate radius
$\ell\le h/(100J_z(s))$ satisfies both tests strictly throughout
the past, using monotonicity of $J_z$ for the first test.
The initial radius is at least $h/J_z(s)$, so even the last
halving leaves a radius greater than $h/(200J_z(s))$.
\end{proof}

We first apply the lemma at the scale
\begin{equation}\label{oldh}
 h_0=\frac{c Q(s)}{R L^2},\qquad d_z(s)\ge h_0/200 .
\end{equation}
The size restrictions follow from \eqref{Jbound} for small $c$.
For a particle ending at distance $0<r_s\le h_0$, let $r_{v'}$
be its earlier distance from the zero on the lift, and set
$U_{v'}=1+(s-v')Q(s)/2$. As long as
$r_{v'}\le 2r_s/U_{v'}^2$ in a backward interval ending at $s$,
the integrated maximum strain difference from the zero on the
segment is bounded by
\[
 CR\int_0^s\frac{r_s}{U_{v'}^2}
       \log(\mathrm e U_{v'}^2/r_s)\dd v'
 \le \frac{CRr_s}{Q(s)}\log(\mathrm e/r_s)<\log(5/4)
\]
by \eqref{mod} and the choice of $c$. But $(\log r_{v'})'$ is
the mean strain on the segment. Integration of \eqref{back}
improves the factor two to $(5/4)e^{m^2\tau^2/4}<2$. Thus the
backward interval reaches zero and \eqref{good} holds.

\subsection{A linear profile transported by the true velocity}\label{insert}

A higher order crossing has no linear part, and at a contact
even the signs on the two sides are the same. We introduce a
linear part into $v$ on just the material intervals above,
following the construction in~\cite[Section~5]{S4}.
At a contact we leave a gap between this linear part and the
unmodified sign on either side. This prevents a new downward
crossing from contributing to the flux.

Choose an even smooth cutoff $\chi$, equal to one on $[-1,1]$,
zero outside $(-2,2)$ and strictly decreasing on $(1,2)$. For
$|\xi|\le32\ell_z(s)$ write $\ell=\ell_z(s)$, $d=d_z(s)$,
$x=X(s,z_0+\xi)$ and $J_\xi=J(s,z_0+\xi)$. Define
\begin{equation}\label{aux}
 v(s,x)=
 \begin{cases}
 w(s,x)+\sigma_z\xi J_\xi\chi(\xi/\ell),&\sigma_z\ne0,\\
 w(s,x)(1-\chi(\xi/(4\ell)))+\xi J_\xi\chi(\xi/\ell),&\sigma_z=0 .
 \end{cases}
\end{equation}
Elsewhere put $v=w$. Between updates the coefficient multiplying
$J_\xi$ is fixed in label coordinates, so $D_t v=qv$.
At a crossing the insertion reinforces the existing sign.
At a contact the new crossing is upward and
$2\ell\le|\xi|\le4\ell$ is vacant. Thus $Z_-^v=Z_-$, and at
each downward crossing
\[
 \gam_z=s_z+\mathbf1_{\{z\in\Act\}} .
\]
These coefficients remain unchanged through the updates.

The comparison $|x-z|\asymp J_z|\xi|$ and Taylor's formula at
the initial label give
\begin{align}
 |w(x)|+|v(x)|&\le C|x-z| &&(|\xi|\le32\ell),\label{upper}\\
 |w(x)|&\le C\ell|x-z| &&(\sigma_z=0,\ |\xi|\le8\ell),\label{removed}\\
 |v(x)|&\ge c|x-z| &&(|x-z|\le d/4).\label{lower}
\end{align}
In \eqref{removed} the starting slope vanishes. In
\eqref{lower} the sign to the right is $\sigma_z$ at crossings
and positive at contacts. In particular
$\|e\|_\infty\le CL^{-2}$, $|m_v|\le C$ and $|M-M_v|\le C$.

We need a uniform estimate on pairs at short distances. If
$Z_v$ is the zero set of $v$, then
\[
 |v(x)|\le CR\dist_\T(x,Z_v).
\]
For true zeros this follows from \eqref{mod}, since each insertion
is bounded by $C$ times the distance both to its center and to
the outside of its $32\ell$ neighborhood. Within such a
neighborhood the coefficient of $J_\xi$ in \eqref{aux} is
uniformly Lipschitz in $\xi$. This gives $|v(x)|\le C|x-y|$
if $y$ is any zero in the same neighborhood. For $y$ in a gap
and $x$ outside the neighborhood use $|x-z|\le C|x-y|$ on
the lift. The gap extends at most $8d$ from $z$ and the
neighborhood reaches at least $16d$.

Only a bounded number of sign arcs are affected by \eqref{aux}.
On every other arc \eqref{arcwise} is still available. Consequently
\begin{equation}\label{smallpair}
 \int_\T p(x)n(x+r)\dd x\le CR^2r^3,\qquad 0<r\le1.
\end{equation}
Indeed $x$ must lie in the last $r$ units of a positive arc.
On an unaffected arc $I$ the integral costs at most $CR_I Rr^3$.
Summing uses $\sum_I R_I\le CY$. Each affected arc costs at
most $CR^2r^3$.

\subsection{The cost of changing the profile}

At a halving, first shrink the linear term with the other cutoff
held fixed. This can only decrease the ordered integral for every
deletion parameter $\eta$. At a contact one must then restore
some true vorticity on $2\ell\le|\xi|\le8\ell$, where $\ell$
is the old radius. Its mass is at most $C\ell d^2$ by
\eqref{removed}, with $d=\ell J_z$. The restored vorticity has
one sign and is separated from all opposite density by at least
$cd$. Indeed the remaining linear term ends at $|\xi|=\ell$,
and the true sign is fixed on both sides up to $32\ell$.
The cost per unit of restored mass is at most
\[
 C\int_{cd}^\infty \frac{R(d+r)}{r^4}\dd r\le CR/d^2
\]
by the bound from the true zero on the lift. The subtractions
in \eqref{pair} are unchanged. Thus the sum of the positive jumps
of $\calE$ is at most
$C\sum_{z\in\Act}\sum_{j\ge0}R(a/R)2^{-j}\le C$.
Simultaneous halvings may be performed successively, since the
neighborhoods are disjoint.

The other cost comes from the difference $Q_e=q-Hv$ in the
interior of the interaction. We claim
\begin{equation}\label{holder}
 [e]_{C^{1/2}}+[Q_e]_{C^{1/2}}\le CR,\qquad
 \|Q_e\|_\infty\le C .
\end{equation}
Take two labels in the current $32\ell$ interval whose images
are a distance $b$ apart. Their earlier separations are at most
$4b$ by the ratio bounds and monotonicity of $J_z$.
Since $\|q_x\|_2\le CR$ by \eqref{element}, the logarithms of
their Jacobians differ by at most $CR\sqrt b$. The Jacobians
themselves differ by at most $CRJ_z\sqrt b$. In $e$ the
coefficient multiplying $J_\xi$ is $O(\ell)$ and uniformly
Lipschitz in $\xi$. Hence the difference in $e$ is at most
$C(b+dR\sqrt b)$. Each correction vanishes at the edge of its
neighborhood and can be extended by zero. The Hilbert transform
preserves $C^{1/2}$. Splitting its integral at $R^{-4}$ now gives
$\|Q_e\|_\infty\le C(RR^{-2}+L^{-2}L)$.

Fix $\epsilon=R^{-10}$ throughout $[0,t]$, and let
\[
 E_>(s)=\int_\T p(x)\int_\epsilon^\infty
                \frac{n(x+r)}{r^4}\dd r\dd x .
\]
The bracket of $Q_e$ costs $CR\sqrt r$ below $\epsilon$ and $C$
above it. By \eqref{smallpair},
\begin{equation}\label{err}
 |\mathcal E_{\rm err}|\le C(R^3\sqrt\epsilon+E_>)
                    \le C(1+E_>).
\end{equation}

\subsection{Cancellation of the flux and the mass bound}

The nonnegative part $E_>$ is useful for the mass. The finite
part at shorter distances has a different use. Its lower bound
contains the accumulated strain with exactly the coefficient
of the boundary flux in Lemma~\ref{ordered}.

\begin{lemma}\label{diss}
The auxiliary profile constructed for the test time $t$ satisfies
\begin{gather}
 \sup_{s\le t}E_>(s)+\int_0^t(1+\mathcal B+M^3)\dd s
 \la R^{2/5}L^C,\label{sumd}\\
 \sup_{s\le t} M(s)\la R^{1/5}L^C,\qquad
 \sup_{s\le t}\log\sH(s)\la R^{17/30}L^C .\label{sumM}
\end{gather}
\end{lemma}

\begin{proof}
\emph{A lower bound at each crossing.}
Fix $s\le t$. At a downward crossing with $\gam_z>0$ choose
\[
 J_*=\mathcal L_z(s)=\max_{0\le v'\le s}J_z(v'),\qquad
 \lambda=\frac{c\epsilon\min(1,\gam_z)}{J_*},\qquad
 \rho_z=\tfrac12\lambda J_z(s).
\]
The factor involving $\gam_z$ makes the construction uniform
even where the slope tends to zero. For $|\xi|\le\lambda$ we have
\[
 \frac{J(v',z_0+\xi)}{J_z(v')}=
 1+O\big((|\xi|/\lambda)^{1/2}\big),\qquad 0\le v'\le s .
\]
Indeed, as long as all ratios lie between $1/2$ and $2$, the
distances from the center are at most $2J_*|\xi|$. Applying
\eqref{mod} and integrating bounds the absolute log ratio by
$CTR\sqrt{J_*|\xi|}$. Since
$R\sqrt{J_*\lambda}\le\sqrt c\,R^{-4}$, this improves the
assumed bounds and proves the estimate.

The label intervals so obtained are disjoint. At inactive simple
zeros this follows from the initial $C^2$ bound, which gives
separation at least a constant times the slope magnitude from
every other zero. The active labels have fixed positive separation
from the rest of the zero set. An inactive interval therefore
avoids all insertions, while an active one lies in the linear
part of \eqref{aux} by \eqref{oldh} and $J_*=J_z(s)$.
On $|x|\le\rho_z$ we obtain
\[
 |v(s,z+x)+\gam_z x|
    \le C\gam_z |x|\sqrt{|x|/\rho_z}.
\]
Indeed $x=J_z(s)\xi(1+O(\sqrt{|\xi|/\lambda}))$ by integration.
The Taylor remainder of the initial profile divided by
$\gam_z|\xi|$ is $O(|\xi|/\lambda)$. The image covers the
stated interval, and choosing $c$ small in the two estimates
ensures agreement of signs with the linear profile there.

For $\eta<r<\rho_z$ retain just the triangle of pairs straddling
$z$. At each distance $r$ their weight is
$\gam_z^2r^3(1/6+O(\sqrt{r/\rho_z}))$. Integration against
$r^{-4}$ and subtraction of $\gam_z^2\log(1/\eta)/6$ give
a lower bound $\gam_z^2(\log\rho_z)/6-C\gam_z^2$.
When $\rho_z\le\eta$ the same lower bound holds for the
subtraction alone. This uniformity permits summation
\emph{before} $\eta\downarrow0$. Indeed
\[
 \log\rho_z=\log(c/2)-10\log R+\log\min(1,\gam_z)
             +\int_0^s q_z(v')\dd v'-\log\mathcal L_z(s).
\]
The slope terms are summable by \eqref{slopes}, and strain is
bounded on every fixed regular interval. The triangles are
disjoint, lie below $\epsilon$, and all discarded pairs have
nonnegative weight. We conclude that
\[
 \calE(s)\ge E_>(s)-C(1+L)+
 \sum_{z\in Z_-}\frac{\gam_z^2}{6}
 \left(\int_0^s q_z(v')\dd v'-\log\mathcal L_z(s)\right).
\]

At time zero $v$ has a uniform Lipschitz bound and a $C^2$ bound
of order $R$, since the initial radii are $a/R$. Below
$\epsilon$ the remainder in \eqref{weightedflux} therefore costs
$O(R^2\epsilon)$ after integration. Above $\epsilon$ and up to
one the left side of \eqref{smallpair} is $O(r^3)$ at time zero.
Use the initial $R_I$ on unaffected arcs and the uniform
Lipschitz bound on the finitely many affected ones. The remaining
tail is bounded, so $\calE(0)\le C(1+L)$.

\emph{The uncancelled expansion.}
On integrating Lemma~\ref{ordered}, the integrals of $q_z$ in
the lower bound cancel the flux, including its negative part.
The remaining logarithms satisfy
$\log\mathcal L_z(s)\le\int_0^s q_z^+(v')\dd v'$. Put
\[
 B_+(s)=\sum_{z\in\Act}q_z(s)+
   \sum_{\substack{z\in Z_-\setminus\Act\\s_z>0}}s_z^2q_z^+(s).
\]
The active strains are positive. The jump bound and \eqref{err}
give
\[
 E_>(s)+\frac2\pi\int_0^s\mathcal B\dd v'
 \le C\left(1+L+\int_0^s(B_++E_>)\dd v'\right).
\]
The pairs with $2\pi\le r\le4\pi$ in $E_>$ control
$(\int_\T p)(\int_\T n)$, and $|m_v|+|M_v-M|\le C$.
Thus $M^2\le C(1+E_>)$. Gronwall's inequality and the cubic
bound in Lemma~\ref{ordered} now yield
\begin{equation}\label{Dq}
 \sup_{0\le s\le t}(E_>(s)+M(s)^2)
 +\int_0^t(\mathcal B+M^3)\dd s
 \la 1+L+\int_0^t B_+(s)\dd s .
\end{equation}

\emph{Testing one sign against the other.}
At an active zero the mass that gives a positive contribution
to $q_z$ at short distances is
\[
 m_z(l)=\int_{z-l}^z w_+\dd x+\int_z^{z+l}(-w)_+\dd x .
\]
We claim that, for $d/8\le l\le 2$,
\begin{equation}\label{tube}
 m_z(l)\le CL\,l^{5/2}\frac{\sqrt{\mathcal B}}d
        +C\ell d^2+C\sum_{j\ne z}m_{{\rm lost},j}(l).
\end{equation}
Here the sum ranges over other active contacts. Its $j$th term
is the integral over $[z-l,z+l]$ of
$|w|\chi(\xi/(4\ell_j))$ in the coordinates at $j$, extended by
zero outside that neighborhood.

First replace $w$ by $v$ and consider the negative mass on the
right. Choose a positive strip at distances $[d/64,d/32]$ from
$z$. Take it on the left for a downward crossing, and on the
right for an upward crossing or a contact. In the latter cases
the negative mass of the auxiliary profile $v$ on the right
starts beyond $d/4$. Thus the strip precedes all the mass under
consideration and has mass at least $cd^2$ by \eqref{lower}.
For each $x$ in it, $G_x$ vanishes at radii below $d/128$.
At every radius in $[2l,4l]$ it is at least
$(4l)^{-5/2}\int_z^{z+l}n$. Compare its means on intervals of
length $\log 2$ in log coordinates, starting where it vanishes
and ending on $[\log(2l),\log(4l)]$. Each step of length at
most $\log 2$ costs $C\sqrt{\D(G_x)}$ by the lower bound on the
kernel at bounded separations. By \eqref{oldh} there are $O(L)$
steps. Squaring and integrating against $p(x)$ on the strip
bounds the tested mass by the first term of \eqref{tube}.
Reflection and reversal of sign give the estimate for positive
mass on the left, using $F_y$.

Only the cutoffs at contacts can decrease a true sign mass.
The loss at $z$ is at most $C\ell d^2$ by \eqref{removed}.
At another contact $j$ the support of the cutoff is separated
from the complement of the $32\ell_j$ neighborhood by at least
$12d_j$, by integration of the Jacobian over a label interval
of length $24\ell_j$. Hence $l\ge12d_j$ whenever this cutoff
contributes. Its mass costs at most $C\ell_jd_j^2\le Cl^2/R$.
Since there are finitely many such contacts and $l\ge d/8$,
we have
\begin{equation}\label{tube2}
 m_z(l)\le CL\,l^{5/2}\frac{\sqrt{\mathcal B}}d+Cl^2/R,
 \qquad d/8\le l\le2 .
\end{equation}

\emph{Strain at an active zero.}
Suppose $Q=q_z$ is larger than a sufficiently large multiple
of $M$. In the Hilbert integral at $z$, distances below
$c_1Q/R$ and above $C_1M/Q$ contribute together at most $Q/3$
in absolute value, by \eqref{mod} and the mass bound. We choose
$c_1$ small and $C_1$ large. Distances below $d/8$ cost at
most $Cd$ by \eqref{upper}, so we may also exclude them.
The remaining range is covered by $O(L)$ dyadic annuli. On
at least one annulus of outer radius
$d/8\le r\le 2C_1M/Q\le1$, the positive contribution is at
least $cQ/L$. The kernel there is positive to the left and
negative to the right, with magnitude at most $C/r$.
Thus $m_z(r)\ge cQr/L$. The loss $Cr^2/R$ is negligible for
large $R$. From \eqref{tube2} and \eqref{oldh},
\[
 \mathcal B\ge\frac{c d^2Q^2}{r^3L^4}
            \ge\frac{cQ^7}{R^2M^3L^8}.
\]
Including the case of smaller $Q$, we have shown
\[
 q_z^+\la M+R^{2/7}L^C M^{3/7}\mathcal B^{1/7}.
\]

\emph{The sum over inactive crossings.}
If $s_z<R^{-1}$, then $s_z^2|q_z|\le Cs_z$ by
\eqref{mod} and $M\le CR$. For $s_z\ge R^{-1}$ and
$Q=q_z(s)>2$, the backward comparison \eqref{back} gives
$q_z>1$ on $[0,s]$. The argument for \eqref{Jbound} and the
distortion estimate at \eqref{oldh} therefore hold for this zero
as well, without an insertion. Take $d=h_0=cQ/(RL^2)$.
The preimage of the segment of radius $d$ lies within
$Cd/J_z(s)\le Cc/(RL^2Q)$ of the initial label. This is a
sufficiently small multiple of $s_z$, and it avoids all
insertions by the initial separation of the active labels.
Taylor's formula and the ratio bound give
\[
 c' s_z|x|\le |v(s,z+x)|=|w(s,z+x)|\le C s_z|x|,
 \qquad |x|\le d .
\]
The signs on the two sides are those of a downward crossing.
The strips in the proof of \eqref{tube} now have mass at
least $c's_zd^2$. There is no local loss, and the other
cutoffs still cost $Cl^2/R$. Repeating the preceding comparison
gives
\[
 q_z^+\le CM+C s_z^{-1/7}R^{2/7}L^C M^{3/7}\mathcal B^{1/7}.
\]
The same bound covers $Q\le2$. Multiplication by $s_z^2$
leaves summable coefficients, since $\sum_z s_z^{13/7}<\infty$.
Thus $B_+$ satisfies the same bound as the strain at a single
active zero, up to a constant depending on the starting profile.

\emph{Closing the estimate.}
Put $S=1+\int_0^t(\mathcal B+M^3)\dd s$. By H\"older's inequality,
$\int_0^t M^{3/7}\mathcal B^{1/7}\dd s\le C S^{2/7}$.
Consequently \eqref{Dq} gives
\[
 S\la 1+L+S^{1/3}+R^{2/7}L^C S^{2/7}.
\]
This bounds $S$ by $CR^{2/5}L^C$. Substitution gives
\begin{equation}\label{downq}
 \int_0^t B_+(s)\dd s\la R^{2/5}L^C .
\end{equation}
A final use of \eqref{Dq} proves \eqref{sumd} and the mass
bound in \eqref{sumM}.

For the Sobolev norm we use~\eqref{soblocal}. At $k=3$ one can
see the cancellation directly,
\[
 D_t w'''=wHw'''+2w'Hw''-2qw''' .
\]
For the middle product, boundedness of $H$ on $L^3$ and
Gagliardo--Nirenberg interpolation give
$\|w'Hw''\|_2\la\|w'\|_6\|w''\|_3\la W\|w'''\|_2$,
with powers $1/3$ and $2/3$ of $\|w'''\|_2$.
Taking account of the divergence of the transport field in
both $L^2$ energies gives $|(\log\sH)'|\le C(W+\|q\|_\infty)$.
By \eqref{element},
\[
 \int_0^t(W+\|q\|_\infty)\dd s
 \la L\left(1+\sqrt R\int_0^t M^{1/2}\dd s\right)
 \la L(1+\sqrt R\, S^{1/6})\la R^{17/30}L^C .
\]
This proves \eqref{sumM}.
\end{proof}

The Sobolev calculation also covers the case $\Act=\varnothing$.
Indeed, splitting the Hilbert integral at $\sH^{-2}$ and using
$\|w_x\|_\infty\le C\sH$ at short distances gives
\begin{equation}\label{logcont}
 |(\log\sH)'|\le C(W+\|q\|_\infty)
              \le C(1+W\log\sH).
\end{equation}
If $W$ stays bounded, Gronwall's inequality bounds $\sH$
throughout the terminal interval.

\section{The Fisher identity and signed moments}\label{signedsection}

The ordered interaction detected positive vorticity followed by
negative vorticity. The derivative of $\F$ contains both orders,
with opposite signs. To control the other order we use a signed
moment, motivated by the weighted energies in~\cite{Chen,S3}.
Here all quantities refer to $w$ itself. The auxiliary profile
will enter again only through the estimates of
Section~\ref{budgets}.

At any material zero $b$ set
\[
 B_b=\fp\int_\R\frac{\sg(x)w(b+x)}{x^2}\dd x .
\]
The subtraction is $2w_x(b)\log(1/\eta)$ with its sign.
At a zero $z$ introduce two quadratic forms
\begin{align*}
 I_z&=-\frac8\pi\int_0^\infty\!\!\int_0^\infty
       \frac{w(z+r)w(z-s)}{(r+s)^3}\dd r\dd s,\\
 J_z^{\rm m}&=2\int_\R\frac{\sg(x)w(z+x)}{x^2}
       \left(q(z+x)-\frac{u(z+x)-u(z)}x\right)\dd x .
\end{align*}
The superscript distinguishes the moment term from the Jacobian.
Both integrals converge absolutely at a regular time. Near the
origin the numerator in $I_z$ is $O(rs)$, and the bracket in
$J_z^{\rm m}$ is $O(|x|)$.

\begin{lemma}\label{fisher}
At the current time put $p_0=w_+$ and $n_0=(-w)_+$, and write
\[
 \mathcal I=\frac8\pi\int_\T\int_0^\infty
  \frac{n_0(x)p_0(x+r)-p_0(x)n_0(x+r)}{r^3}\dd r\dd x .
\]
Then
\[
 \F'=2\sum_z s_zq_z+\mathcal I,\qquad
 B_b'=2w_x(b)q_b+J_b^{\rm m}.
\]
For each zero $z$, let
\[
 F(\log r)=r^{-3/2}\int_0^r w(z+s)\dd s,\qquad
 G(\log r)=-r^{-3/2}\int_0^r w(z-s)\dd s,
\]
and set $D_z=\D(F)+\D(G)$. Then
\begin{equation}\label{strict}
 I_z-\tfrac34 J_z^{\rm m}\le -c_{\rm m}D_z,\qquad
 c_{\rm m}=\frac1\pi\left(\frac34-\frac7{4\pi}\right)>0 .
\end{equation}
\end{lemma}

\begin{proof}
\emph{The fluxes.}
On every material sign arc \eqref{flow} gives the conservation
law
\[
 \partial_t\left(\frac{w_x^2}{|w|}\right)
 +\partial_x\left(u\frac{w_x^2}{|w|}\right)
 =2\sg(w)w_x H w_x .
\]
First work on a single arc over a compact regular time interval.
Its length has a positive minimum. Delete a strip of width $\eta$
at either end and integrate in space and time. In the direction
from an endpoint into the arc the fluid velocity relative to the
moving cut is $\eta q_z+O(\eta^2)$. At a simple endpoint the
density there is $s_z/\eta+O(1)$, giving an incoming flux
$s_zq_z$. At a degenerate end the bound for $G^2/g$ in
Lemma~\ref{budget} is uniform near that end, since the opposite
end stays away. Hence the flux there tends to zero.

The logarithmic subtractions are constant in time. Take the
limit on this arc first and then sum the integrated identities.
The finite parts are absolutely summable at both times. The
boundary terms are summable by \eqref{slopes}, and the source is
absolutely integrable on the compact space-time region and
vanishes almost everywhere on the zero set. This order of
operations allows the arc lengths to tend to zero.
The total flux and integrated spatial source are continuous in
time by slope conservation and dominated convergence in material
coordinates.

The corresponding computation for $B_b$ uses the relative
velocity $u(b+x)-u(b)$ in coordinates moving with $b$.
Integrating by parts on $\eta<|x|<A$ gives the interior term
$J_b^{\rm m}$ with these same cuts. Each inner end contributes
$w_x(b)q_b+O(\eta)$, and the outer terms are $O(A^{-2})$.
This proves the identity for $B_b$.

\emph{The two orders of a pair.}
The spatial integral of the Fisher source is
$-4\int_\T p_0'Hn_0'$ by the almost everywhere chain rule and
skew-adjointness. To integrate by parts through the singular
kernel, multiply the Hilbert multipliers by $\rho^{|j|}$ with
$0<\rho<1$, and denote the convolution kernel by $k_\rho$.
This regularization converges strongly on $L^2$. Two integrations
by parts give
\[
 4\iint_{\T^2} p_0(x)n_0(y) k_\rho''(x-y)\dd x\dd y .
\]
The geometric series gives
$|k_\rho''(r)|\le C\dist_\T(r,0)^{-3}$ uniformly in $\rho$.
For $p_0(x)>0$ put $d=\dist_\T(x,Z)$ and let $r$ be the shortest
displacement from $x$ to $y$. On the support of $n_0$ one has
$|r|\ge d$, $p_0(x)\le C_*d$ and $n_0(y)\le C_*|r|$.
The integral of the absolute majorant in $y$ is thus bounded by
$C_*d\int_d^\pi r^{-2}\dd r\le C_*$. Here $C_*$ may depend on
the regular interval. This justifies dominated convergence even
at an accumulation of zeros. Off the diagonal the limiting
kernel is
\[
 \lim_{\rho\uparrow1} k_\rho''(r)
 =\frac2\pi\sum_{j\in\mathbb Z}(r+2\pi j)^{-3}.
\]
Unfolding the two directions on the lift yields $\mathcal I$
with the indicated signs.

\emph{A comparison on the two rays.}
We give the logarithmic calculation of~\cite[Section~3]{S3}
for signed profiles, as in~\cite[Section~6]{S4}. With
$\partial$ denoting differentiation in the log variable and
the pairings taken on $\R$, the identities are
\begin{align*}
 \pi I_z&=8\langle(\partial+3/2)F,k_0*(\partial+3/2)G\rangle,\\
 \pi J_z^{\rm m}&=\D(F)+\D(G)+4\langle F,k_3*G\rangle,
\end{align*}
where
\[
 k_0(b)=(2\cosh(b/2))^{-3},\qquad
 4k_3(b)=\operatorname{sech}(b/2)+\operatorname{sech}^3(b/2).
\]
For the first identity use
$(\partial+3/2)F(\log r)=r^{-1/2}w(z+r)$ and the analogous
identity for $G$. For the second, begin with compactly supported
line data vanishing near the origin, using the line Hilbert
transform. The two interactions confined to a single ray give
$\D(F)$ and $\D(G)$ by \eqref{oneside} with the sign reversed.
The identity holds for signed densities by the same calculation.

The kernel of the cross term on $w(z+r),-w(z-s)$ in
$\pi J_z^{\rm m}$ is $2(K(r,s)+K(s,r))$, where
\[
 K(r,s)=r^{-3}\left(\log(1+r/s)-\frac r{r+s}\right),
 \qquad K_{rs}=\frac{3r+s}{r^2s(r+s)^3}.
\]
Integrate by parts against the two primitives. At infinity the
primitives are bounded and the boundary terms vanish by decay
of the kernel and its first derivatives. In log coordinates the
factor $(rs)^{5/2}$ multiplying
$2(K_{rs}(r,s)+K_{rs}(s,r))$ gives precisely $4k_3(\log(r/s))$.

\emph{Removing the line cutoffs.}
At fixed outer radius remove the inner cut by the uniform
Lipschitz estimate used in \eqref{oneside}. Near zero the
bracket is uniformly $O_*(|x|^{1/2})$, so the integrand in
$J_z^{\rm m}$ is bounded by $C_*|x|^{-1/2}$. In $I_z$ use the
integrable bound $C_*rs/(r+s)^3$ there.

For the outer cut multiply $w(z+x)$ by a fixed smooth even
function of $x/A$ equal to one on $[-1,1]$ and zero off $[-2,2]$.
The log profiles and their log derivatives are uniformly
$O_*(r^{1/2})$ near zero and $O_*(r^{-1/2})$ at infinity.
Hence the profiles converge in $H^1$ for these successive limits.
The original integral for $I_z$ also converges by domination.

For $J_z^{\rm m}$ it suffices to compare the transformed strain
minus its average between $0$ and $x$. The periodic transform of
$w-m$ equals its line principal value with symmetric tails, by
the cotangent expansion. On $|x|\le A/2$ the discarded part of
this line transform has derivative $O_*(A^{-2})$. Indeed
$w-m$ has a bounded primitive, so integration by parts against
the differentiated kernel gains one power of $A^{-1}$, also
where the cutoff varies. The transform of the cut-off constant
has derivative $O(|m|/A)$ by dilation. The error in the bracket
is therefore $O_*(|x|/A)$, which costs $O_*((1+\log A)/A)$
after integration since $w(z)=0$. On $|x|>A/2$ use the global
$O_*(1+\log A)$ bound on the truncated transform, obtained by
the uniform Lipschitz estimate at short distances and the size
of the support elsewhere. The tail costs the same order.
This proves both identities for the periodic lift.

\emph{Why the coefficient is $3/4$.}
Use $\widehat h(\xi)=\int_\R e^{-i\xi b}h(b)\dd b$ with
Fourier measure $\dd\xi/(2\pi)$. The transforms of
$\operatorname{sech}(b/2)$ and $\operatorname{sech}^3(b/2)$ are
respectively
\[
 2\pi\operatorname{sech}(\pi\xi),\qquad
 \pi(1+4\xi^2)\operatorname{sech}(\pi\xi).
\]
The first follows by substituting $e^b$ in the beta integral,
and the second follows by differentiating the first profile
twice. The multiplier of $\D$ is
$\mu(\xi)=2\pi\xi\tanh(\pi\xi)$. Indeed, with $k$ as in
Section~\ref{quadratic}, integration by parts gives
\begin{align*}
 4\int_0^\infty (1-\cos(\xi b))k(b)\dd b
 &=2\xi\int_0^\infty\frac{\sin(\xi b)}{\sinh(b/2)}\dd b\\
 &=4\xi^2\sum_{j\ge0}\frac1{(j+1/2)^2+\xi^2}=\mu(\xi).
\end{align*}
The last equality uses the logarithmic derivative of the product
for $\cosh(\pi\xi)$.

The multiplier of the mixed term in $\pi(I_z-cJ_z^{\rm m})$ is
\[
 \pi\big((\xi^2+9/4)(1+4\xi^2)-c(3+4\xi^2)\big)
       \operatorname{sech}(\pi\xi).
\]
Since $\mu(0)=0$, the constant term must vanish for comparison
with $\D$ on arbitrary signed profiles. This fixes $c=3/4$.
The remaining multiplier is
$\pi(4\xi^4+7\xi^2)\operatorname{sech}(\pi\xi)$, bounded by
$2\kappa_1\mu(\xi)$ with $\kappa_1=7/(4\pi)$ by the first two
terms of the power series for $\sinh(\pi|\xi|)$.
Using $2|\widehat F\widehat G|\le|\widehat F|^2+|\widehat G|^2$
now gives \eqref{strict}. The strict difference
$3/4-\kappa_1$ leaves control of both signed primitives.
\end{proof}

\section{Distortion at the active zeros}\label{improve}

The linear core of the auxiliary profile has radius comparable to
$d_z$. The lower bound~\eqref{oldh} for this radius suffices to
control the mass. We now need a little more. In estimating the
interaction of two points of the same sign across $z$, the first
bound gives a power $16/15$ of $R$. We will improve it to $134/135$.
Crossing the exponent one is what allows us to absorb the error.

Fix $t<T$. All quantities below are evaluated on $[0,t]$, with
$R=R(t)$ and $L=\log(\mathrm e R)$ held fixed. Put
\begin{align*}
 V&=1+Y+\sum_{b\in\Centers}D_b,\qquad D=1+\mathcal B,\\
 \mathcal A&=\frac8\pi\sum_{z\in\Act}\int_0^\infty\!\!\int_0^\infty
 \frac{[w(z+r)w(z-v)]_+}{(r+v)^3}\dd r\dd v .
\end{align*}
Here $D_b$ is the sum of the two forms in~\eqref{strict}.
Thus $V$ depends only on the true solution, whereas $D$ uses
the auxiliary profile. The sum defining $\mathcal A$ uses one
representative of each active zero and both entire rays from it.

\subsection{Mass near a center}

For $b\in\Centers$ the logarithmic profiles of Lemma~\ref{fisher}
give the signed primitive estimate
\begin{equation}\label{upprimitive}
 \left|\int_0^y w(b\pm v)\dd v\right|
       \la L\sqrt V\,y^{3/2},\qquad 0<y\le 8\pi .
\end{equation}
Denote either profile by $\Phi$. For $y\le R^{-4}$,
$|\Phi(\log y)|\la R\sqrt y$ by~\eqref{mod}. Its mean on a unit
interval centered at $-4\log R$ is bounded too. For larger $y$,
move this interval to $\log y$ in $O(L)$ steps of length at most
one. Each change in mean is at most $C\sqrt V$ by Cauchy--Schwarz,
since the kernel in $\D$ is bounded below at distances at most two.

Now halve the interval about $\log y$ successively down to length
comparable to $R^{-2}$. On a parent interval of length $\lambda$
the kernel is at least $c/\lambda^2$, so the change in mean is
still at most $C\sqrt V$. The last mean differs from the point
value by $O(R^{-1})$, since $|\Phi'(\log y)|\la R$ on this range
by~\eqref{mod} and~\eqref{element}. This proves~\eqref{upprimitive}.

The same estimate holds for the integral of $|w|$. On each
principal piece take a difference of signed primitives from $b$.
There are boundedly many such pieces on these lifts. All omitted
pieces together contribute at most
\[
 C\min\{y,Y y^2\}\le C\sqrt Y\, y^{3/2}.
\]
The first bound uses Lemma~\ref{omit} and the second uses
\eqref{arcwise} with $\sum_I R_I\la Y$, since $b$ is a zero.
This explains the instantaneous $Y$ in $V$. In particular
$M\la 1+L\sqrt V$.

At an active zero write $Q=q_z$, $P=P_z$, $\Pi=1+P$. The pressure
gives a second bound for the mass. First observe that
\begin{equation}\label{qpressure}
 \int_0^t Q^{7/2}\dd s\la R^{7/5}L^C,\qquad
 \int_0^t P\dd s\la R^{4/5}L^C,\qquad
 \int_0^t \frac{P}{Q^2}\dd s\la1 .
\end{equation}
Indeed, by the estimate for $q_z^+$ in the proof of Lemma~\ref{diss},
\[
 Q^{7/2}\la M^{7/2}+R L^C M^{3/2}\mathcal B^{1/2}.
\]
Use $\int M^{7/2}\le(\sup M)^{1/2}\int M^3$ and
Cauchy--Schwarz on the product, followed by~\eqref{sumd}
and~\eqref{sumM}. For the second and third estimates integrate
\eqref{ric} and $(1/Q)'=(P-m^2/2)/Q^2-1/2$, respectively, using
$Q\ge1$ and $\int_0^t Q^2\dd s\la R^{4/5}L^C$.

We claim that
\begin{equation}\label{pmass}
 \int_{z-l}^{z+l}|w|\la L^C l\sqrt\Pi,\qquad R^{-4}\le l\le1 .
\end{equation}
The imaginary part of the trace~\eqref{trace} is
$[f(z+x)-f(z)]/x$. Its derivative is bounded by $CR$ for
$0<|x|\le 2$, since $f_x=m-w$ and $|w(z+x)|\la R|x|$
by~\eqref{mod} and~\eqref{element}. Thus its value differs by
$O(R^{-11})$ from its mean on a centered interval of length
$R^{-12}$. The mean is $O(\sqrt{LP})$ by the trace estimate.
Consequently each signed primitive from $z$ up to distance $l$
is bounded by $Cl(1+\sqrt{LP})$. Take differences on principal
pieces as before. On the omitted pieces the integral of $|w|$
is $O(l)$ by Lemma~\ref{omit}.

\subsection{The first estimate of the same-sign interaction}

Outside the square $0<r,v\le1$, the integral for each zero in
$\mathcal A$ is bounded by $CM^2$ by summation over periods.
Inside, use dyadic shells $l/2<\max(r,v)\le l$.
For $l<d_z/8$, the linear bound~\eqref{upper} gives $Cl$ per
shell, even at a contact. For $l\ge d_z/8$ both masses satisfy
\eqref{pmass}, since $d_z/8\ge R^{-4}$ for $R$ large
by~\eqref{oldh}. We can also use~\eqref{tube2} for one of them,
on the left for positive pairs and on the right for negative pairs.
The loss $Cl^2/R$ in that estimate can be paired with $CRl^2$
from~\eqref{mod}, for a cost $Cl$ after division by $l^3$.
Thus whenever $d_z\ge h/200$ the shell costs at most
\begin{equation}\label{minshell}
 Cl+C L^C\min\{\Pi/l,\ \sqrt{\Pi D}\sqrt l/h\}.
\end{equation}

Only $O(L)$ shells need the second term. Take
$h=h_0=cQ/(R L^2)$, as in~\eqref{oldh}. Integrating the two
entries separately and using~\eqref{qpressure} gives, up to
powers of $L$,
\[
 \min\left\{\frac{R^{4/5}}{l},
 R\sqrt l\left(\int_0^t\frac{\Pi}{Q^2}\dd s\right)^{1/2}
          \left(\int_0^t D\dd s\right)^{1/2}\right\}
 \la L^C\min\{R^{4/5}/l,R^{6/5}\sqrt l\}.
\]
The geometric mean with weights $1/3,2/3$ eliminates $l$.
Using~\eqref{sumd} also for $\int M^2$, we get
\begin{equation}\label{roughA}
 \int_0^t\mathcal A\dd s\la L^C R^{16/15}.
\end{equation}
We use this estimate only to improve the radius.

\subsection{Hardy's inequality and the omitted arcs}\label{hardystep}

We need to know what is lost when the signed moments are added.
On a sign arc of length $\lambda$ measured from $z$ towards $z'$,
write $g=|w|$ and set
\[
 I=\int_{k_z}^{\lambda-k_{z'}}g(x)x^{-2}\dd x,\qquad
 E=\int_{k_z}^{\lambda-k_{z'}}\frac{g'(x)^2}{g(x)}\dd x .
\]
Integration by parts gives $I\le C s_z+\sqrt{I E}$, since the
outer boundary term is nonpositive and the inner one is zero
at a degenerate endpoint. Using $2\sqrt{I E}\le I+E$ gives
\begin{equation}\label{archardy}
 I\le E+C s_z .
\end{equation}
In particular the coefficient of $E$ is one. The far strip costs
$O(s_{z'})$ by Taylor's formula and $4k_{z'}\le\lambda$.
The near strip, when present, has finite part
$s_z\log k_z+O(s_z)$.

There is a useful absolute version centered at any zero $b$.
Integrate by parts on $k_b<|x|<\pi$ with $g(x)=|w(b+x)|$.
In the integral of $|g'|/|x|$, the strip about another simple zero
$z$ costs $O(s_z)$, since there $|x|\ge3k_z$ and $|g'|\la s_z$.
Off all strips use Cauchy--Schwarz as above. The integral on
$|x|\ge\pi$ is $O(M)$ by periodicity. Summing by~\eqref{slopes}
and using the strip estimate of Lemma~\ref{budget}, we find
\begin{equation}\label{hardy}
 \max\left\{|B_b|,\int_{|x|>k_b}\frac{|w(b+x)|}{x^2}\dd x\right\}
 \le \F+C(1+\log\sH+M)\la Y .
\end{equation}
For $B_b$ this includes the signed finite part at $b$.

We can now discard pairs with an omitted endpoint in two different
integrals. The distinction is that $I_z$ has a prescribed center
while $\mathcal I$ does not.

\paragraph{Pairs across a fixed zero.}
Suppose the left point in $I_z$ is omitted. Bound its vorticity
by a constant. If the right distance $r$ is at least $k_z$,
integrate the left distance $v$ first and use~\eqref{hardy}.
For $0<r<k_z$ use the linear bound on both strips when $v<k_z$,
and the uniform bound at the omitted point otherwise. The cost is
at most a constant times
\[
 \int_0^{k_z}\!\!\int_0^{k_z}\frac{rv}{(r+v)^3}\dd v\dd r
 +\int_0^{k_z}r\dd r\int_{k_z}^\infty v^{-3}\dd v
 \la k_z+1 .
\]
This case is absent if $k_z=0$. Interchange the two points to
obtain the same total bound $CY$ for an omitted right point.

\paragraph{Pairs in the Fisher derivative.}
For separations at least one the cost is $O(M^2)$ by summing over
periods. For smaller separations fix one point $x$ on a sign arc
$I$ and suppose the opposite point is omitted. Its distance from
$x$ is at least $\dist(x,\partial I)$. Bounding its density and
integrating the separation first gives
$C|w(x)|/\dist(x,\partial I)^2$. Off the strips its integral over
all arcs is $O(Y)$ by~\eqref{archardy} from each end and the
summability of the boundary terms.

If $x$ lies on a simple strip at $z$, separations below $k_z$
can reach the opposite sign only across $z$. The two linear
bounds give $O(s_z^2 k_z)$ after integration, as above. For
larger separations use the uniform bound on the omitted density
and $\int_0^{k_z}s_z r\dd r= s_z k_z^2/2$, at cost $O(s_z)$.
These estimates sum by~\eqref{slopes}. In particular all bounds
for omitted pairs here use $Y$ at the current time.

\subsection{What the full signed moments control}

Set $U=\sum_{b\in\Centers} B_b$. The signed source $\mathcal I$ in
Lemma~\ref{fisher} can be written as
\[
 \mathcal I=\sum_{z\ \mathrm{retained}}\alpha_z I_z
                   +O(Y+M^2).
\]
Indeed, fix a principal pair $x<y$ on the lift, taking $x$ modulo
the period. Unfolding the finite sum counts the intervening copies
of each center. There are $O(1+y-x)$ such copies, so the tail
with the cubic denominator is summable. The coefficient of
$8|w(x)w(y)|/(\pi(y-x)^3)$ is
\[
 -\sg w(x)\sg w(y)\sum_{\substack{x<z<y\\z\ \mathrm{retained}}}\alpha_z
   =\tfrac12(\sg w(y)-\sg w(x))
\]
by Section~\ref{selection}. This is precisely the coefficient
in $\mathcal I$. Pairs with an omitted point were estimated in
Section~\ref{hardystep}.

For $z\in\Centers$ use~\eqref{strict} in the form
\[
 \alpha_z I_z-\tfrac34 J_z^{\rm m}
 \le -c_{\rm m}D_z+(\alpha_z-1)I_z .
\]
The last coefficient is nonpositive and vanishes unless $z$ is
active. A retained zero outside $\Centers$ contributes $-I_z$.
In either remainder only pairs of equal sign can give a positive
term. If the center is inactive, principal points of equal sign
on opposite sides of this retained zero belong to distinct retained
intervals, so they straddle an active zero. At separations below
one the same pair is counted at most once per center,
hence at most a fixed number of times. The resulting bound is
$C\mathcal A$ for short pairs and $CM^2$ for the rest.

The flux terms are $O(\|q\|_\infty)$ by~\eqref{slopes}. Adding
$c_{\rm m}Y$ to both sides now gives
\begin{equation}\label{dissf}
 (\F-\tfrac34 U)' + c_{\rm m}(V-1)
 \la \mathcal A+\|q\|_\infty+Y+M^2 .
\end{equation}
By~\eqref{element} and~\eqref{sumd},
\begin{equation}\label{strainint}
 \int_0^t\|q\|_\infty\dd s
 \la L\left(1+\sqrt R\int_0^t\sqrt M\dd s\right)
 \la R^{17/30} L^C .
\end{equation}
The lower bound $\F-\tfrac34 U\ge-CR$ from~\eqref{hardy}
is enough for the moment. Integration of~\eqref{dissf} using
\eqref{roughA} gives
\begin{equation}\label{rough}
 \int_0^t V\dd s\la R^{16/15}L^C .
\end{equation}
This use of $U$ tolerates repeated counting of the same arc.

\subsection{A larger radius from the past strain}

The mass estimate~\eqref{upprimitive} has an extra half power of
the radius compared with a bound by the supremum of $|w|$.
We use it to improve the modulus of the strain at each active zero,
\begin{equation}\label{upmod}
 |q(z+x)-Q|\la L^C\left(\sqrt{rV}
        +R^{1/2}V^{1/4}r^{3/4}+R^{-1}\right),
 \qquad 0<r=|x|\le1/8 .
\end{equation}
For $r<R^{-4}$ use~\eqref{mod}. Otherwise the mass in
$|y-z|\le3r$ is $O(L\sqrt V\,r^{3/2})$. Integrate $|w_x|$ from
$z$, using Cauchy--Schwarz against the Fisher density off the
strips and the bounded derivative on them. This gives
\[
 \sup_{|y-z|\le3r}|w(y)|
 \la L^{1/2}R^{1/2}V^{1/4}r^{3/4}+r .
\]
For the local Hilbert transforms, use this supremum outside
symmetric intervals of radius $R^{-6}$ about the two evaluation
points. Inside these intervals subtract the central value and
use $\|w_x\|_2\la R$ for a cost of $O(R^{-2})$. At distance
$l$ between $3r$ and one, the kernel difference is $O(r/l^2)$.
The cost per dyadic shell is $CLr\sqrt{V/l}$ by the absolute
version of~\eqref{upprimitive}. Summation and the remaining
tail $O(Mr)$ give~\eqref{upmod}.

Extend $V$ by zero off $[0,t]$. For the zero under consideration
put
\[
 V_*(s)=1+\sup_{\ell\ge1/Q(s)}
                \frac1\ell\int_{s-\ell}^s V(v)\dd v.
\]
The shortest averaging time is set by the current strain.
Choose a fixed exponent $N$ sufficiently large and let
\begin{equation}\label{upnew}
 h_1=cL^{-N}\min\left\{1,\frac{Q^2}{V_*},
 \frac{Q^{4/3}}{R^{2/3}V_*^{1/3}},\frac{Q^2}{R^{6/5}}\right\},
 \qquad h=\max\{h_0,h_1\}.
\end{equation}
The first and last entries ensure $h_1\le L^{-2}$ and
$h_1/J_z(s)\le a/R$ by~\eqref{Jbound}. We claim that
$d_z(s)\ge h/200$ for the very same auxiliary function used
in~\eqref{roughA}. By Lemma~\ref{transfer} we need only check
\eqref{good} at radius $h_1$.

Follow a particle ending at distance $0<r_s\le h_1$ and write
$U_v=1+(s-v)Q(s)/2$. Assume backwards that $r_v\le2r_s/U_v^2$.
For dyadic $j\ge1$, the times $j\le U_v<2j$ belong to an interval
ending at $s$ of length $4j/Q(s)$. The mean of $V$ there is at most
$V_*(s)$. In~\eqref{upmod} the first two terms gain factors $j^{-1}$
and $j^{-3/2}$ from the distance. H\"older's inequality on the
interval and summation over $O(L)$ choices of $j$ therefore bound
the time integral of the largest strain difference on the entire
segment by
\[
 C L^C\left(\frac{\sqrt{h_1 V_*}}{Q}
     +\frac{R^{1/2}V_*^{1/4}h_1^{3/4}}{Q}+R^{-1}\right).
\]
The exponent outside the parentheses is independent of $N$.
Choose $N$ first and then $R$ large. By~\eqref{upnew} the result
is less than $\log(5/4)$. As in~\eqref{oldh}, integrating the
mean strain with~\eqref{back} improves the factor two to
$(5/4)e^{m^2\tau^2/4}<2$. This proves the claim.

\subsection{Averaging at the strain time scale}

We shall prove
\begin{equation}\label{pay}
 \int_0^t\frac{\Pi}{h}\dd s\la R^{58/45}L^C .
\end{equation}
The point of the averaging is that $P$ may be large on a very
short interval even when $Q$ is moderate. We estimate the integral
of $P$ from the first visit to a strain band until the end of the
corresponding time interval. A bound on the number of visits is
unnecessary.

For dyadic $A$ put $E_A=\{s\in[0,t]:A\le Q(s)<2A\}$. For each
nonempty band, $1/2\le A\la R$. Divide the line into cells of
length $\delta_0/A$, $\delta_0=1/(16(1+m^2))$, and keep the
cells $I$ meeting $E_A$. Use full lengths even at the ends of
$[0,t]$. Write $S_A=\sum_I |I|$ and $V_I=\sup_{I\cap E_A}V_*$.
Then
\begin{align}
 \int_{I\cap E_A}\Pi\dd s&\la A,\label{cellpress}\\
 \sum_I |I|V_I&\la L\left(1+\int_0^t V\dd s\right),\label{cellbound}\\
 A^{7/2}S_A&\la R^{7/5}L^C,\qquad A S_A\la R^{2/5}L^C .
 \label{cellnumber}
\end{align}

At the first point of the closure of $I\cap E_A$ we have
$Q\le2A$. Since $Q'\le(1+m^2)Q^2/2$, the strain stays below
$4A$ during the rest of the cell up to $t$. Integrate~\eqref{ric}
over that part and use $P\ge0$ to obtain~\eqref{cellpress}.
The constant in $\Pi$ costs at most $\delta_0/A\la A$.

For~\eqref{cellbound}, averaging lengths are at least $1/(2A)$.
An interval used in such an average is covered by a concentric
enlargement of $I$ of radius $2^j/A$ comparable to the averaging
length. We need only $0\le j\le C L$, since increasing the length
beyond $T+1/A$ cannot improve an average of the zero extension.
At fixed $j$ the enlarged intervals overlap at most $C2^j$ times.
Multiplying each integral by $|I|A/2^j$ and summing first over
$I$ proves the bound.

When $A>2Q(0)$, a point of $E_A$ has a full preceding interval
of length $\delta_0/A$ on which $Q\ge A/2$. This follows from
$(1/Q)'\ge-(1+m^2)/2$, which also precludes the interval from
reaching time zero. Choose one such point per cell. The preceding
intervals overlap at most three times. Apply~\eqref{qpressure}
to obtain the first estimate of~\eqref{cellnumber}. The bounded
bands follow from $S_A\la1$, and interpolation with this last
bound gives the second estimate.

Finally, bound $1/h$ by $C L^N$ times the sum of the four
reciprocals in~\eqref{upnew}. The first and last terms cost
$O(R^{4/5}L^C)$ and $O(R^{6/5}L^C)$ by~\eqref{qpressure}.
On a single band the other two give
\begin{align*}
 \int_{E_A}\frac{\Pi V_*}{Q^2}\dd s
 &\la\sum_I |I| V_I\la L^C R^{16/15},\\
 R^{2/3}\int_{E_A}\frac{\Pi V_*^{1/3}}{Q^{4/3}}\dd s
 &\la R^{2/3}\left(\sum_I |I|V_I\right)^{1/3}(A S_A)^{2/3}\\
 &\la L^C R^{2/3+16/45+4/15}=L^C R^{58/45}.
\end{align*}
This uses~\eqref{rough} and~\eqref{cellpress}--\eqref{cellnumber}.
Summing over $O(L)$ bands proves~\eqref{pay}.

Return to~\eqref{minshell}. The $Cl$ errors sum geometrically.
With weights $1/3,2/3$ the two entries of the minimum give
$(\Pi/h)^{2/3}D^{1/3}$, independent of $l$. Only $O(L)$ shells
need this bound. By H\"older, \eqref{pay} and~\eqref{sumd},
\begin{align}
 \int_0^t\mathcal A\dd s&\la R^{134/135}L^C,\label{smallA}\\
 \int_0^t V\dd s&\la R .\label{smallU}
\end{align}
Indeed $(2/3)(58/45)+(1/3)(2/5)=134/135$. Substitution
in~\eqref{dissf} gives the second line by~\eqref{hardy}
and~\eqref{strainint}. The first line is sublinear in $R$.
The second is only linear, so any further use of $V$ must carry
a small factor.

\section{One-sided moments on disjoint sets}\label{disjoint}

The full moments in Section~\ref{improve} gave us control of the strain
near the active zeros. They leave a difficulty in estimating $\F$
itself. Applying \eqref{hardy} to several centers can use the Fisher
integral on one arc several times. We now use the assignment of arcs
in \cite[Sections 8 and 9]{S4} on the finite family selected in
Section~\ref{selection}. The other arcs will enter through their
uniform bound on $|w|$.

Fix $c=99/100$. If the principal arcs all have the same sign, each
pair in $\mathcal I$ has an omitted endpoint. At distances below one
we have the bound $CY$ of Section~\ref{improve}. At greater distances
we bound the omitted factor by a constant and integrate the other
factor over a period, at a total cost of $CM$. By Lemma~\ref{fisher},
\[
 \F'\le C(Y+\|q\|_\infty).
\]
In this case set $B_{\rm loc}=D_{\rm loc}=\mathcal C=0$ and go
directly to Section~\ref{closure}.

\subsection{Assigning each arc to one center}

Suppose both signs occur among the principal arcs. At each retained
upward zero $b_i\in\Sel$ take the two intervals bounded by consecutive
retained zeros and meeting at $b_i$. On the principal arcs of the
right interval put $p_i(r)=w(b_i+r)$, and on those of the left
interval put $n_i(r)=-w(b_i-r)$. Extend both functions by zero to the
rest of $r>0$, without repeating them periodically. Each is nonnegative,
compactly supported and Lipschitz. In fact each support consists of
finitely many closed arcs with material endpoints at which $w$ vanishes.
A gap in the support may contain infinitely many omitted arcs.

For $v$ in the family of all $p_i,n_i$ set
\[
 F_v(\log r)=r^{-3/2}\int_0^r v(s)\dd s,\qquad
 B(v)=\fp\int_0^\infty\frac{v(r)}{r^2}\dd r .
\]
At radius $\eta$ the subtraction is $v'(0+)\log(1/\eta)$.
The slope is conserved by \eqref{flow} and is zero if the support
stays away from the center. Write
\[
 B_{\rm loc}=\sum_v B(v),\qquad D_{\rm loc}=\sum_v\D(F_v).
\]

On an assigned arc let $x$ be distance from the endpoint $z$ facing
the center. Since $x\le r$, the Hardy estimate of
Section~\ref{improve} bounds the integral of $v/r^2$ off the two
endpoint strips by the Fisher integral there plus a constant. The
far strip contributes $O(1)$. If $z\ne b_i$ and $k_z>0$, the near
strip also contributes $O(1)$ since $r\ge3k_z$ on it by
Lemma~\ref{budget}. For $z=b_i$ and $k_z>0$ its finite part is
$s_z\log k_z+O(s_z)$. A degenerate endpoint has no strip.

Every principal arc occurs exactly once. We can therefore bound the
sum of the Fisher integrals off the strips by the integral off
\emph{all} strips, including the nonnegative contribution of the
omitted arcs. By \eqref{slopes} and the strip estimates this gives
\begin{equation}\label{unique}
 \begin{aligned}
 B_{\rm loc}&\le\F+C(1+\log\sH),\\
 \F-cB_{\rm loc}&\ge(1-c)\F-C(1+\log\sH).
 \end{aligned}
\end{equation}
The coefficient one in the first line leaves a positive multiple of
$\F$ in the second. We now determine the effect of the assignment on
the derivative of the moments.

\subsection{The contribution of a source}

In coordinates moving with $b_i$ the velocity on the right is
$u(b_i+r)-u(b_i)$. Differentiating with a lower cutoff $\eta$ and
integrating the transport term by parts yields
\[
 B(p_i)'=p_i'(0+)q_{b_i}
 +2\int_0^\infty\frac{p_i(r)}{r^2}
 \left(q(b_i+r)-\frac{u(b_i+r)-u(b_i)}r\right)\dd r .
\]
The first term is the limiting flux at $\eta$. On any fixed
compact time interval all other endpoints stay a positive distance
from the center and have zero flux. Reflection about $b_i$ followed by negation of the
vorticity gives the formula for $n_i$.

We call $b_i+r$ the observation point. In $\pi B(p_i)'$ the kernel
multiplying $p_i(r)w(b_i+y)$ on the lift is
\begin{equation}\label{source}
 T(r,y)=\frac{2}{r^3}
 \left(\frac r{r-y}-\log\frac{|r-y|}{|y|}\right).
\end{equation}
The logarithm comes from averaging the Hilbert kernel over $(0,r)$.
One can first take a symmetric finite sum of its translates in the
partial fraction formula for the periodic kernel. The combined
expression is $O(1/(r y^2))$ for $|y|>2r$, so the tails converge
absolutely after multiplication by $p_i(r)$. At $y=r$ the pole is
taken in principal value. The part with source $p_i$ on this very
copy contributes $\D(F_{p_i})$, since the source in
\eqref{oneside} has the opposite sign. Thus the total contribution of
the profiles acting on themselves to $\pi(\F-cB_{\rm loc})'$ is
$-cD_{\rm loc}$.

We can estimate all omitted sources at once. Let $w_{\rm om}$ equal
$w$ on omitted arcs and zero elsewhere. It is continuous and has
weak derivative $w_x$ on those arcs and zero elsewhere, by integration
by parts on the individual arcs. Lemmas~\ref{omit} and \ref{budget}
give $\|w_{\rm om}\|_\infty\la1$ and $\|w_{\rm om}'\|_2\la Y$.
Splitting the Hilbert integral at $Y^{-4}$ gives
$\|Hw_{\rm om}\|_\infty\la\log(\mathrm e Y)$. For $r\ge k_{b_i}$
the absolute Hardy bound in \eqref{hardy} gives a total
cost $CY\log(\mathrm e Y)$. Below $k_{b_i}$ the difference between
$Hw_{\rm om}$ and its average is $O(Y\sqrt r)$ by the $L^2$ bound on
its derivative, and $p_i(r)\la r$. This part costs $O(Y)$.
In $\pi\F'$ the pairs with an omitted endpoint cost
$O(Y+M^2)$ by Section~\ref{improve}.

\subsection{The two orders of opposite signs}

Consider principal points on the lift in increasing order, taking
the first point modulo the period. If a positive point precedes a
negative one, their contribution to $\mathcal I$ is negative.
Seen from the positive point, the negative source has
$y>r$ and $T(r,y)<0$, since $\log(1+x)<x$ for $x=r/(y-r)>0$.
The signed source thus increases $B_{\rm loc}$. Reflection gives
the same conclusion at the other point. All three terms may be
dropped in an upper bound on $(\F-cB_{\rm loc})'$.

In the reverse order the first and last retained transitions between
the points are upward. Their centers may coincide. Thus
\[
 b_i-r<b_i\le b_j<b_j+s .
\]
Here and below the centers are lifted with their intervals. Put
$h=b_j-b_i$ and $d=r+s+h$.
Figure~\ref{arcfig} illustrates the distinction between the distance
of the centers and the distance of the points.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=stealth]
 \draw[black!60,thin,->] (-.36,0)--(13.5,0);
 \foreach \a/\b in {0/2.85,7/9.5}{
   \draw[black!75,line width=1.5pt] (\a,0)--(\b,0);
   \node at ({(\a+\b)/2},.37) {$-$};
 }
 \foreach \a/\b in {4.1/7,10.65/13.15}{
   \draw[blue!65!black,line width=1.5pt] (\a,0)--(\b,0);
   \node[blue!65!black] at ({(\a+\b)/2},.37) {$+$};
 }
 \foreach \a/\b in {2.85/4.1,9.5/10.65}{
   \draw[white,line width=2pt] (\a,0)--(\b,0);
   \draw[black!70,densely dotted,thick] (\a,0)--(\b,0);
 }
 \foreach \x in {0,7,13.15} \fill (\x,0) circle (2.3pt);
 \foreach \x in {2.85,4.1,9.5,10.65}
    \draw[fill=white] (\x,0) circle (1.95pt);
 \foreach \x in {0.83,12.42} \draw[thick] (\x,-.12)--(\x,.12);
 \foreach \x/\txt in {0/z_0,0.83/x,2.85/b_i,7/a,9.5/b_j,12.42/y,13.15/z_1}
   \node[below=3pt] at (\x,0) {$\txt$};
 \foreach \x in {0.83,2.85,9.5,12.42}
   \draw[thin,black!45] (\x,.15)--(\x,.95);
 \foreach \a/\b/\txt in {0.83/2.85/r,2.85/9.5/h,9.5/12.42/s}
   \draw[<->,thin] (\a,.88)--node[fill=white,inner sep=2pt] {$\txt$} (\b,.88);
\end{tikzpicture}
\caption{Four principal arcs on the lift. The solid dots are active
zeros, and the dotted gaps may contain infinitely many omitted arcs.
The upward centers $b_i,b_j$ are chosen at the left ends of the gaps.
The pair $x,y$ has separation $r+h+s$. The two positive arcs
straddle the active zero $a$, as do the two negative arcs.}
\label{arcfig}
\end{figure}

Since $T(r,-y)=-2K(r,y)$ for $y>0$,
the kernel on $n_i(r)p_j(s)$ in $\pi(\F-cB_{\rm loc})'$ is
\begin{equation}\label{pairK}
 \begin{aligned}
 J^h(r,s)&=\frac8{d^3}-2c\big(K(r,s+h)+K(s,r+h)\big),\\
 K(r,y)&=\frac1{r^3}\left(\log(1+r/y)-\frac{r}{r+y}\right).
 \end{aligned}
\end{equation}
The two terms involving $K$ are nonpositive in $J^h$. For $h\ge1$
the first term costs at most $CM^2$ after summing over all copies.

Write $h_{ij}\in[0,2\pi)$ for the directed distance from $b_i$ to
$b_j$, with $h_{ii}=0$. For each ordered pair of centers there is
at most one relative lift with $0\le h<1$. We keep the full profiles
for these lifts and put
\[
 \mathcal C=\sum_{i,j:\,h_{ij}<1}
 \int_0^\infty\!\!\int_0^\infty
 n_i(r)p_j(s)J^{h_{ij}}(r,s)\dd r\dd s .
\]
This restriction is on the centers alone. A restriction on $d$ would
cut across the two profiles and prevent the separation of variables
in Section~\ref{comparison}.

\subsection{Sources of the same sign}

Two principal points of the same sign in different retained intervals
have an active zero between them by Section~\ref{selection}. For a
separation $d<1$, integrating their absolute product against $d^{-3}$
therefore costs at most $C\mathcal A$. Indeed one can use the distances
to the intervening zero as the two integration variables in $\mathcal A$.
For $d\ge1$ a bounded number of copies costs $CM^2$. The constants
may depend on the fixed number of principal arcs.

The same estimates will apply to the off-diagonal terms in
Section~\ref{comparison}.
To keep track of the powers put $\delta=1/1000$ and write
\[
 \mathcal R=L^C\left[R^{2\delta}(\mathcal A+M^2)
       +R^{-\delta/2}V+1+M\sqrt V\right],
\]
where the fixed power of $L$ may be increased. By \eqref{sumd},
\eqref{smallA} and \eqref{smallU},
\begin{equation}\label{rem}
 \int_0^t\mathcal R\dd s\la L^C R^{1-1/2000}.
\end{equation}
Indeed $134/135+2\delta<1-\delta/2$,
$\int_0^t M^2\dd s\la L^C R^{4/15}$ and
$\int_0^t M\sqrt V\dd s\la L^C R^{2/15+1/2}$.
When the two distances from a center are very different, we use
the bounds on the absolute mass from \eqref{mod} and the discussion
following \eqref{upprimitive},
\begin{equation}\label{two}
 m_i(a)=\int_{b_i-a}^{b_i+a}|w(x)|\dd x
 \la\min\{Ra^2,L\sqrt V\,a^{3/2}\}.
\end{equation}
They hold for $0<a\le8\pi$ and, by periodicity, up to any fixed radius
with a change of constant.

Fix a positive observation point $b_i+r$. Any principal positive
source outside the chosen copy of $p_i$ has $y>r$ or $y<0$. In
the latter case $|y|\gtrsim R^{-1}L^{-2}$. The retained interval
ending at $b_i$ contains a negative principal arc with an active
endpoint $z$. Its length is at least $16d_z$ by
Section~\ref{intervals}, so \eqref{oldh} gives the assertion.

For $|y|>8\pi$ the decay of \eqref{source} gives a bound
$CM\int_0^\infty p_i(r)r^{-1}\dd r\la CLM\sqrt V$, by summing
\eqref{two} on dyadic shells. For the remaining copies set $d=|r-y|$.
If $d\le2r$, then $|T(r,y)|\la Ld^{-3}$. For $y<0$ use the lower
bound on $|y|$ in the logarithm, and for $y>r$ use
$\log(1+r/d)\le r/d$. When $d>2r$, the linear terms in
\eqref{source} cancel, giving $|T(r,y)|\la1/(rd^2)$.
Consequently the region $d\le R^\delta r$ contributes at most
$CL R^\delta(\mathcal A+M^2)$.

In the remaining region, for $R^\delta>2$, group points by
$r\asymp a$ and $d\asymp l$ dyadically. Then $|y|\asymp l$ and
$a\la lR^{-\delta}$. The cost per box is bounded by
\[
 \frac{C m_i(a)m_i(Cl)}{al^2}
 \la \min\{R^2a,L^2V\sqrt{a/l}\},
\]
where $a,l$ denote upper radii. For $l\ge R^{-4}$ the sum of
$\sqrt{a/l}$ is $O(R^{-\delta/2})$ at each of $O(L)$ scales.
Below $R^{-4}$ the first bound sums to $O(R^{-2})$ over both
indices. Reflection handles the negative profiles. Including the
endpoint fluxes, which cost $O(\|q\|_\infty)$ by \eqref{slopes},
we have proved
\begin{equation}\label{before}
 \pi(\F-cB_{\rm loc})'
 \le -cD_{\rm loc}+\mathcal C+
 C\big(\mathcal R+\|q\|_\infty+Y\log(\mathrm e Y)\big).
\end{equation}

\section{Comparing all mixed terms at once}\label{comparison}

Each negative profile can interact with many positive profiles in
$\mathcal C$. Applying a two-profile estimate to each pair would
use the same term of $D_{\rm loc}$ repeatedly. The separation $h$
suggests another approach. In a Laplace integral for a power of
$(r+s+h)^{-1}$ the centers enter through $e^{-\xi h}$. At each
$\xi$ we shall use this factor to replace interactions of opposite
signs by interactions within each sign. Between different centers
the latter have already been estimated in Section~\ref{disjoint}.
Only the diagonal will require a precise constant.

\begin{lemma}\label{multi}
For $c=99/100$ the mixed contribution satisfies
\[
 \mathcal C\le\frac{10-4c}{4\pi}D_{\rm loc}+C\mathcal R .
\]
\end{lemma}
\begin{proof}
\emph{Passing from the densities to their primitives.}
Fix $h=h_{ij}<1$ and write $d=r+s+h$. The identities
\[
 K_y(r,y)=-\frac1{ry(r+y)^2},\qquad
 K_{ry}(r,y)=\frac{3r+y}{r^2y(r+y)^3}
\]
give the following kernel on
$F_{n_i}(\log r)F_{p_j}(\log s)\dd\log r\dd\log s$,
\begin{equation}\label{kernel}
 \begin{aligned}
 H^h&=(rs)^{5/2}\partial_r\partial_s J^h\\
 &=(rs)^{5/2}\left[\frac{96}{d^5}
 -\frac{2c}{d^3}\left(\frac{d+2r}{r^2(s+h)}
                 +\frac{d+2s}{s^2(r+h)}\right)\right].
 \end{aligned}
\end{equation}
To justify this step even when the centers coincide, take each of
$d^{-3}$, $K(r,s+h)$ and $K(s,r+h)$ separately. Each vanishes at
infinity in either variable and equals the integral of its nonnegative
mixed derivative over $[r,\infty)\times[s,\infty)$. Tonelli's theorem
then puts one primitive on each factor. The two primitives and the
change of measure supply $(rs)^{5/2}$. Each unsigned term in
\eqref{kernel} is bounded by its value at $h=0$, hence by
$C\sqrt{rs}/(r+s)$. The functions $F_v(\log r)$ and $F_v'(\log r)$
are $O(\sqrt r)$ at zero and $O(r^{-3/2})$ at infinity since $v$
is Lipschitz, vanishes at zero and has compact support. Here the prime
denotes differentiation in the logarithmic variable. These bounds
prove finiteness term by term.

\smallskip
\noindent\emph{Choosing a kernel for the derivatives.}
The dissipation $\D$ controls differences of the primitives.
To compare with it, we seek an upper bound for $H^h$ of the form
$D_rD_sG^h$, where $D_r=r\partial_r$ and $D_s=s\partial_s$.
Put $u=rs/d^2$, $v=h/d$ for the following calculation. The powers
$W_j^h=(\sqrt{rs}/d)^j$ satisfy, at fixed $h$,
\[
 D_rD_sW_j^h=W_j^h\left[j^2(v/2-1/4)+j(j+1)u\right].
\]
For coincident centers \eqref{kernel} gives
$H^0/\sqrt u=96u^2-8cu-2c$. Matching the coefficients of $u^2$
and $u$ in $D_rD_sG^0/\sqrt u$ determines the combination
\[
 G^h=8W_3^h+(9-4c)W_1^h .
\]
At $h=0$ the difference after division by $\sqrt u$ is
$3c-9/4>0$. We claim that for all $h\ge0$,
\begin{equation}\label{major}
 H^h\le D_rD_sG^h .
\end{equation}
Indeed, for $x=r/d$, $y=s/d$ the two fractions in \eqref{kernel}
combine using $(1-x)(1-y)=u+v$ and
\[
 y^2(1+2x)(1-y)+x^2(1+2y)(1-x)
 =v(1-v)^2+u(1-v-2v^2)+4u^2.
\]
Substitution of $c=99/100$ gives
\[
 \begin{aligned}
 \frac{u+v}{\sqrt u}(D_rD_sG^h-H^h)
 &=\frac9{50}\big[200u^2v+u(178v^2-41v+4)\\
 &\hspace{45mm}{}+v(11v^2-8v+4)\big].
 \end{aligned}
\]
The quadratics in $v$ have positive leading coefficients and
discriminants $-1167$ and $-112$. This proves \eqref{major}.

The order of the next two operations matters. The primitives are
nonnegative, so we may integrate \eqref{major} against their product.
We can then integrate by parts in both logarithmic variables, obtaining
the upper bound
\[
 \iint G^h F_{n_i}'(\log r)F_{p_j}'(\log s)\dd\log r\dd\log s .
\]
The boundary terms vanish by the decay of the profiles and boundedness
of $G^h$ and its first logarithmic derivatives. The differentiated
profiles can have either sign.

\smallskip
\noindent\emph{A positive matrix on the circle.}
For $k=1,3$ and $\xi>0$ let
\[
 A_{v,k}(\xi)=\int_0^\infty F_v'(\log r)
             (\xi r)^{k/2}e^{-\xi r}\dd\log r .
\]
By the Laplace integral for $d^{-k}$ the contribution of $W_k^h$ is
\[
 \int_0^\infty e^{-\xi h}A_{n_i,k}(\xi)A_{p_j,k}(\xi)
                 \frac{\dd\xi}{\Gamma(k)\xi}.
\]
The same calculation with absolute values on the differentiated
profiles gives a finite integral since $W_k^h\le2^{-k}$ and
$F_v'\in L^1(\R)$.

At fixed $\xi$ define $E_{ij}=\exp(-\xi\dist_\T(b_i,b_j))$.
The periodic extension of $e^{-\xi|x|}$ from $[-\pi,\pi]$ has
Fourier coefficients
\[
 \frac{\xi(1-(-1)^m e^{-\pi\xi})}{\pi(\xi^2+m^2)}
 \qquad (m\in\mathbb Z).
\]
They are positive and summable. The Fourier series thus expresses
$E$ as a positive sum of rank-one positive semidefinite matrices.
For fixed $k$ put $a_i=|A_{n_i,k}(\xi)|$,
$b_i^*=|A_{p_i,k}(\xi)|$. On the pairs in $\mathcal C$ the directed
distance is less than one, so it agrees with the circular distance.
We obtain
\[
 \sum_{i,j:\,h_{ij}<1} e^{-\xi h_{ij}} A_{n_i,k}A_{p_j,k}
 \le a^{\mathsf T}E b^*
 \le \tfrac12\big(a^{\mathsf T}E a+(b^*)^{\mathsf T}E b^*\big).
\]
For the first inequality we take absolute values before adding the
missing pairs and use entrywise positivity. For the second we use
positive semidefiniteness on $a-b^*$. We can integrate this inequality
for each $k$ and add the results with the positive coefficients in
$G^h$.

\smallskip
\noindent\emph{The diagonal.}
Since $E_{ii}=1$, every profile contributes exactly once through
$\tfrac12|A_{v,k}|^2$. Reversing the Laplace integral and combining
the powers gives one half of the form with kernel $G^0$ on $F_v'$.
In the difference variable $x=\log r-\log s$ we have
$W_1^0=\tfrac12\operatorname{sech}(x/2)$ and $W_3^0=(W_1^0)^3$.
By Section~\ref{signedsection} the multiplier on $F_v$, before
halving, satisfies
\[
 \pi\zeta^2(10-4c+4\zeta^2)\operatorname{sech}(\pi\zeta)
 \le \frac{10-4c}{2\pi}\,2\pi\zeta\tanh(\pi\zeta).
\]
Indeed for $x=\pi|\zeta|$ this follows from
$\sinh x\ge x+x^3/6$ and $(10-4c)\pi^2\ge24$.
The multiplier $2\pi\zeta\tanh(\pi\zeta)$ is that of $\D$, so the
diagonal contributes at most $(10-4c)D_{\rm loc}/(4\pi)$.

\smallskip
\noindent\emph{Distinct centers.}
Each remaining product involves two profiles of the same sign.
To return to their densities use
$F_v'(\log r)=r^{-1/2}v(r)-\tfrac32 F_v(\log r)$ and
$x^{k/2}e^{-x}\le C\sqrt x\,e^{-x/2}$. These give
\[
 |A_{v,k}(\xi)|\la\sqrt\xi
 \int_0^\infty e^{-\xi r/2}\frac{v(r)}r\dd r .
\]
For the term involving $F_v$, reverse the order of integration and
use $\int_r^\infty e^{-\xi y/2}y^{-2}\dd y\le e^{-\xi r/2}/r$.
Integrating the product bound against $e^{-\xi\dist_\T(b_i,b_j)}
\dd\xi/\xi$ now bounds the cost for $v_i,v_j$ by
\begin{equation}\label{off}
 C\int_0^\infty\!\!\int_0^\infty
 \frac{v_i(r)v_j(s)}{rs\,S}\dd r\dd s,\qquad
 S=r+s+\dist_\T(b_i,b_j).
\end{equation}

If $\min(r,s)\ge R^{-\delta}S$, the kernel is at most
$R^{2\delta}/S^3$. Lift the centers at their circular distance
and lift the profiles with them. The physical separation of the
two points is at most $S$. They belong to distinct retained
intervals of the same sign, so there is an active zero between them.
The inverse cube estimate of Section~\ref{disjoint} bounds this
part by $CR^{2\delta}(\mathcal A+M^2)$.

Otherwise group the three lengths into dyadic shells
$r\asymp a$, $s\asymp b$, $S\asymp l$. We have $a,b\la l$ and
$\min(a,b)\la R^{-\delta}l$. By \eqref{two} each box contributes
at most
\[
 C\min\left\{\frac{R^2ab}l,\ L^2V\frac{\sqrt{ab}}l\right\}.
\]
For $l\ge R^{-4}$ sum first over $a\la R^{-\delta}l$, $b\la l$
and then with $a,b$ interchanged. The two geometric sums of
$\sqrt{ab}/l$ give $O(R^{-\delta/2})$ in all at this scale.
There are $O(L)$ such scales since $S\le5\pi$. For $l<R^{-4}$ the
first bound sums to $O(R^2l)$ per scale and $O(R^{-2})$ in total.
Thus all contributions from distinct centers are bounded by
$C\mathcal R$, as required.
\end{proof}

\section{The continuation estimate}\label{closure}

\begin{proof}[Proof of Theorem~\ref{global}]
Suppose the maximal forward lifespan is finite and use the fixed
restart of Section~\ref{reduction}. If the exceptional set is empty,
compactness bounds $W=\|w\|_\infty$ on the entire remaining interval.
Then~\eqref{logcont} and Section~\ref{local} give a contradiction.

Otherwise fix $0<t<T$, and construct the auxiliary function on $[0,t]$
using the single number $R=R(t)$ from~\eqref{running}. Suppose first
that both principal signs occur. With $c=99/100$ we have
\[
 \frac{10-4c}{4\pi}=\frac{151}{100\pi}<0.481<c .
\]
Hence Lemma~\ref{multi} absorbs the mixed term in~\eqref{before}.
Write $E_{\rm loc}=\F-cB_{\rm loc}$. At every $0\le v\le t$,
\begin{align*}
 E_{\rm loc}(v)
 &\le E_{\rm loc}(0)+C\int_0^v
       \big(\mathcal R+\|q\|_\infty+Y\log(\mathrm e Y)\big)\dd s\\
 &\le C\left(1+R^{1-1/2000}L^C+
                      \int_0^v R(s)\log(\mathrm e R(s))\dd s\right)
\end{align*}
by~\eqref{rem} and~\eqref{strainint}. The same estimate with
$E_{\rm loc}=\F$ follows directly from the one-sign case of
Section~\ref{disjoint}.

The initial value in this inequality is independent of $t$.
Indeed the principal arcs and the centers were chosen once for
the entire terminal interval. Lemma~\ref{budget} bounds the initial
Fisher finite part, and the strip calculation and~\eqref{archardy}
bound the initial one-sided finite parts in absolute value.
Only the auxiliary ordered interaction depends on the choice of
$t$ at the restart. Its initial $O(1+L)$ contribution has already
been included in~\eqref{sumd}.

By~\eqref{unique}, the upper bound on $E_{\rm loc}$ controls
$(1-c)\F$ up to $C(1+\log\sH)$. Both $\log\sH$ and $M$ have
sublinear bounds in~\eqref{sumM}. Taking the supremum over $v$
therefore gives
\begin{equation}\label{final}
 R(t)\le C\left(1+R(t)^{1-1/2000}\log^C(\mathrm e R(t))
            +\int_0^t R(s)\log(\mathrm e R(s))\dd s\right).
\end{equation}
The omitted arcs entered through $Y(s)$, so the integral retains
the running value $R(s)$. Using the larger $R(t)$ there would
give a term of order $t R(t)\log(\mathrm e R(t))$.
The separate power term with the fixed value $R(t)$ is
$o(R(t))$ and can be absorbed above
a fixed threshold. Enlarging the constant covers smaller values.

Consequently, with a constant $C_{\rm end}\ge1$ independent of $t$,
\[
 R(t)\le\mathfrak R(t)
       :=C_{\rm end}\left(1+\int_0^t R(s)\log(\mathrm e R(s))\dd s\right).
\]
Since $\mathfrak R'\le C_{\rm end}\mathfrak R\log(\mathrm e\mathfrak R)$,
integration gives
\[
 R(t)\le\exp\!\big((1+\log C_{\rm end})e^{C_{\rm end}t}-1\big),\qquad 0\le t<T .
\]
This bounds $\log\sH$ up to $T$ by~\eqref{element}, and hence
bounds the $H^3$ norm there. Section~\ref{local} again contradicts
maximality. Thus the solution exists for all positive times.
Applying the same result to $-w_0$ and reversing time gives the
negative times, since $(-w(-t),-u(-t))$ solves~\eqref{dg}.
The strain bound on compact time intervals follows by Sobolev
embedding.
\end{proof}

The role of smoothness at an accumulation point can now be
isolated. In Lemma~\ref{flatinterval} any fixed power bound on
the Jacobian would suffice if the initial vorticity and its first
two derivatives vanished to sufficiently high order. Once the
flat labels have been excluded, the estimates on the remaining
infinite family of arcs use the conserved slopes. The compactness
argument selects the active labels for a fixed solution. It gives
no bound on their number in terms of the initial $H^3$ norm alone.

\clearpage
\printbibliography[heading=bibintoc]
\end{document}